\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.2in,textheight=8.9in,
  hcentering,top=1.05in,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,booktabs,array,tabularx}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb,amsfonts,lmodern}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Stateless Unbounded-Collusion Adaptive KP-ABE for NC\string^1 with Polynomial Modulus from Plain Decision-LWE},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Attribute-based encryption, adaptive security, plain decision-LWE, polynomial modulus, unbounded collusions}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Rring}{\mathcal{R}}
\newcommand{\Adv}{\operatorname{Adv}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\up}{\operatorname{up}}
\newcommand{\dig}{\operatorname{dig}}
\newcommand{\round}{\operatorname{round}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\NCone}{\mathrm{NC}^1}
\newcommand{\Fthree}{\mathbb{F}_3}
\newcommand{\Ffour}{\mathbb{F}_4}
\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\Zring}{\mathbb{Z}}

\title{\vspace{-1.8em}\large\bfseries Stateless Unbounded-Collusion Adaptive KP-ABE for $\NCone$\\[3pt]
with Polynomial Modulus from Plain Decision-LWE}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.}}
\date{2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
Lu's adaptive key-policy attribute-based encryption (KP-ABE) for logarithmic-depth Boolean circuits ($\NCone$) needs no bound on key queries at setup. In his plain-LWE instantiation (ePrint~2026/3474, Theorem~7.7 and Table~1), both the modulus and the modulus-to-noise ratio grow superpolynomially. We construct stateless public-key $\NCone$ KP-ABE with both quantities polynomial in the LWE dimension $n$. For polynomial attribute length $\ell$ and any fixed logarithmic depth bound $d\le c\log_2 n$, the modulus is $q=3^{64h}<T^{102}$ with $T=2^h=\poly(n,\ell,2^d)$. Centered-binomial errors with standard deviation $\sigma=n/\sqrt{2}$ and support $[-n^2,n^2]$ give a ratio of $\Theta(T^{64\log_2 3}/n)$. Under ordinary polynomial-time hardness of this plain decision-LWE problem, we prove adaptive IND-CPA security in the standard model against any polynomial number of colluding key holders. The query bound affects the reduction loss but not the algorithms or object sizes. For each fixed honest key and accepted attribute, decryption error over fresh encryption coins is negligible. In the proof, the programmed seeds selected by each rejecting input are jointly uniform. This lets us defer the choice between paired noisy encodings. Diagonal erasure rows preserve full column rank across all labels at rounding boundaries. Additive branching-program evaluation bounds the shift in the inner-box sampler that simulates a whole trial without a trapdoor. We also give a discrete-Gaussian variant, capacity and collision bounds for explicit protected-layer grids, and an exact-arithmetic verifier for finite instances.
\end{abstract}

\begingroup
\small
\setlength{\parskip}{0pt}
\def\addvspace#1{\vskip 3pt}
\setcounter{tocdepth}{1}
\renewcommand{\contentsname}{\normalsize Contents}
\tableofcontents
\endgroup
\clearpage

\section{Introduction, Statement of Results, and Related Work}\label{sec:intro}

An adaptive client can collect policy keys before choosing its challenge attribute. The simulator must answer before it knows which seeds the client will be able to read. Lu achieves this with stateless key generation and public encryption. What changes here is the growth of the plain-LWE modulus and modulus-to-noise ratio:

\makebox[9em][l]{\emph{Lu, Theorem~7.7}}Both exponential in the square root of the dimension.

\makebox[9em][l]{\emph{Theorem~\ref{thm:main} here}}Both polynomial in the dimension.

These rates describe the stated instantiations. We assume the \emph{average-case} decision-LWE distributions of Section~\ref{sec:params}. We neither use a worst-case lattice reduction nor infer an approximation factor from the modulus.

\subsection{Main theorem and security model}\label{sec:main-statement}

Let $n \ge 2$ be the security parameter and LWE dimension. Setup fixes the attribute length $\ell \ge 1$ and depth bound $d \ge 0$. Circuits may have arbitrary binary Boolean gates, constants, literals and unrestricted fan-out. We unfold the output cone, represent unary gates by truth tables ignoring the second argument, and pad shorter branches with projections and dummy constant subtrees. Even with sharing, the resulting complete formula has $N = 2^d$ leaf occurrences and at most $2N - 1$ nodes. Policies may be supplied or stored in this form. For $\ell \le \poly(n)$ and $d \le c\log_2 n$ with any fixed $c > 0$, the formula has polynomial size, including at depth zero. Setup and the LWE distinguisher receive the same public bounds or compute them efficiently from $n$. Polynomial size in $n$ is for each fixed choice of bound sequences. A negligible function is eventually smaller in magnitude than $n^{-b}$ for every constant $b > 0$.

\begin{theorem}\label{thm:main}
Under ordinary polynomial-time hardness of the plain decision-LWE assumption~\eqref{eq:lwe}---whose modulus $q = 3^{64h} < T^{102}$ and modulus-to-noise ratio $q/\sigma = \Theta(T^{64\log_2 3}/n)$ are both strictly polynomial in $n$ for $\ell \le \poly(n)$ and $d \le c\log_2 n$---there is a stateless, public-key, adaptively IND-CPA secure KP-ABE scheme for these $\NCone$ policies in the standard model. There is no query bound in the algorithms or their parameters ($Q^0$ scheme sizes). Setup, encryption, key generation, decryption, and all four object lengths (public key, master secret key, ciphertext, and secret key) are polynomial in $n, \ell, 2^d$, hence polynomial in $n, \ell, d$ on the stated domain. For fixed honestly generated parameters and key, and every accepted attribute, the decryption error over fresh encryption coins is at most $2^{1-\lambda}$. For each probabilistic polynomial-time adversary there is a probabilistic polynomial-time ordinary decision-LWE distinguisher with the explicit loss~\eqref{eq:final-loss}, requiring one LWE sample matrix per run. All algorithms are classical and operate in the standard model; an optional discrete-Gaussian plain-LWE instantiation of width $\Theta(n)$ with the same polynomial modulus is given in Section~\ref{sec:gaussian}.
\end{theorem}

The ciphertext carries a public attribute and encrypts one bit. In the adaptive IND-CPA game the client receives the public key, requests keys for adaptively chosen policies, submits $(x, \mu_0, \mu_1)$ and receives an encryption of $\mu_b$ under $x$. Adaptive key queries may continue. Every policy requested in either phase must reject $x$; policies may repeat, overlap or be negated. The challenger checks syntax and legality as soon as possible and scores zero on any violation, including failure to issue a challenge. Advantage is the absolute difference between the probabilities of outputting $1$ for $b = 0$ and $b = 1$.

Let $Q$ be any polynomial bound on the \emph{client's} total number of queries across both phases. No scheme algorithm receives or depends on $Q$. The reduction uses $Q$ to count hybrids and bound statistical errors. For polynomial-length messages we encrypt bits independently under the same setup and keys. A hybrid argument for advantage and a union bound for correctness error each cost a factor linear in message length.

\subsection{Scope and comparison with prior work}\label{sec:novelty}

\paragraph{What changes relative to Lu.}
George Lu~\cite{Lu26} obtains adaptive public-key $\NCone$ KP-ABE from plain LWE in the standard model. Definitions~3.1--3.2 allow polynomially many rejecting keys before and after a single challenge. Constructions~7.1 and~7.6 issue keys with fresh coins and no counter. Thus the query bound already enters the loss of Theorem~7.7 rather than setup or object sizes. Theorem~7.9 treats general circuits under a different assumption, succinct LWE.

The difference lies in the \emph{numerical parameters} of Theorem~7.7. In the December 2026 report, Appendix~A.1, Table~1 and Appendix~A.3 take $\theta=(\lambda+n+s)^C$ for a sufficiently large constant $C$, where $n$ and $s$ denote Lu's input length and size bound. At dimension $\nu=\theta^2$ the modulus is a prime $q\in[2^{40\theta},2^{41\theta})$, whereas the Gaussian width is only $\sigma=\theta^3$. Thus both $q$ and $q/\sigma$ are $2^{\Theta(\sqrt{\nu})}$. This calculation gives neither a lower bound for Lu's method nor a priority claim. Our dimension is $n$, and both quantities are polynomial in $n$.

Width conventions matter for this comparison. In~\eqref{eq:lwe} the sum of $n^2$ independent differences of fair bits has variance $n^2/2$. Thus $\sigma=n/\sqrt{2}$ is a standard deviation, not the support bound $B=n^2$. In Section~\ref{sec:gaussian} we instead use Gaussian width $\Theta(n)$ and truncate at $|j|\le B$.

\paragraph{Broader literature as of January~3, 2027.}
Table~\ref{tab:lit} separates the parameter comparison from differences in functionality, assumptions and the timing of key queries.
\begin{itemize}
\item \emph{Broadcast versus predicate evaluation.} Waters and Wu~\cite{WW26} give adaptive setup-free flexible broadcast encryption; Shang and Shikata~\cite{SS26} report fully succinct adaptive broadcast encryption with a public recipient set. Both use plain LWE with polynomial ratio. For a fixed $x$, even just the conjunctions of subsets of the $\ell$ literals true at $x$ give $2^\ell$ accepting policies. Listing one recipient per such policy is not a polynomial-time KP-ABE encryption algorithm.
\item \emph{Extra assumptions.} Nassar~\cite{Nas26} combines witness encryption with LWE for succinct adaptive KP-ABE for bounded-depth circuits. In the December~24 version, $N=\lambda+d+2$, $q=2^{cN^4}$ and the Gaussian width is polynomial in $N$, so the ratio is superpolynomial.
\item \emph{Policy class.} Goyal, Koppula, and Rajasree~\cite{GKR25} derive adaptive HIBE from selective IBE. Prefix subtrees are nested or disjoint, unlike the acceptance sets of $x_1$ and $x_2$. This excludes direct representation by one prefix per predicate, not arbitrary compilers.
\item \emph{Timing and direction.} In semi-adaptive circuit ABE~\cite{BV16,CW24} the client commits to its attribute after setup but before obtaining keys. The generic transformation in~\cite{GKW16} also targets semi-adaptivity. Tsabary~\cite{Tsa19} allows full adaptivity for constant-width $t$-CNF policies on ciphertexts rather than arbitrary $\NCone$ policies on keys.
\end{itemize}

\begin{table}[p]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{3.2cm} >{\raggedright\arraybackslash}p{3.9cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Work} & \textbf{Primitive and security} & \textbf{Assumption or distinction} \\
\midrule
GVW~\cite{GVW13} (STOC'13) & Selective circuit KP-ABE & Depth-dependent LWE; full conversion uses $2^{O(\ell)}$ hardness. \\
BGG+~\cite{BGG14} (EC'14) & Key-homomorphic encryption; arithmetic circuit ABE & Selective game; guessing a binary attribute loses $2^\ell$. \\
LW~\cite{LW14} (EC'14), BM~\cite{BM23} (TCC'24) & Restrictions on reductions & Checkable prefix encryption (LW); pairwise friendly, checkable ABE (BM). \\
BV~\cite{BV16} (CRYPTO'16), GKW~\cite{GKW16} (TCC'16) & Unbounded attributes (BV); generic FE compiler (GKW) & Semi-adaptive; GKW uses selective FE, garbling and public-key encryption. \\
Tsabary~\cite{Tsa19} (CRYPTO'19, 2019/365) & Fully secure lattice CP-ABE & Constant-width $t$-CNF ciphertext policies, not general $\NCone$ KP-ABE. \\
KNYY~\cite{KNYY20} (AC'20) & Adaptive inner-product encryption & Subexponential modulus; weak attribute hiding via a separate conversion. \\
DKW~\cite{DKW21} (EC'21) & Decentralized MA-ABE for DNF & Static security in the random oracle model; sharing motivates Sections~\ref{sec:matrix} through~\ref{sec:planes}. \\
Wee~\cite{Wee22} (TCC'21) & Public-key DFA ABE & Keys fixed before the public key; $B$ collusions, $\widetilde{O}(\ell+B)$ ciphertext. \\
WW~\cite{WW24} (TCC'24, 2024/1486) & Fully adaptive circuit ABE & Witness encryption, statistically sound NIZKs, and OWFs. \\
CW~\cite{CW24} (AC'24, 2024/1507) & Unbounded-attribute, unbounded-collusion circuit ABE & Semi-adaptive security only. \\
GKR~\cite{GKR25} (CRYPTO'25, 2025/291) & Adaptive HIBE from selective IBE & Hierarchical prefix matching only, not arbitrary $\NCone$ predicates. \\
Wee~\cite{Wee25} (EC'25), WW~\cite{WW25} (CRYPTO'25) & Selective circuit KP/CP-ABE; distributed broadcast and registered KP-ABE & Succinct LWE; registered ABE in~\cite{WW25} also uses random oracles. \\
Datta et al.~\cite{DRTV26} (CCS'26) & Large-universe KP, CP and MA-ABE & Subset policies lifted to DNF; random oracles, selective KP/CP and static MA. \\
TW~\cite{TW26} (CRYPTO'26) & Formula and span-program KP-ABE & Bilinear $k$-Lin; Theorem~6.1 gives semi-adaptivity (no keys before challenge). \\
CG~\cite{CG26} (AC'26) & Output-adaptive circuit CP-ABE & Fix $f$ before setup; choose target $y$ at challenge. \\
Waters--Wu~\cite{WW26} (2026/3383) & Adaptive flexible broadcast encryption & Plain poly-modulus LWE; broadcast recipient-set membership only. \\
\textbf{Lu~\cite{Lu26} (2026/3474, Thm.~7.7)} & \textbf{Adaptive $Q^0$ stateless public-key $\NCone$ KP-ABE} & \textbf{Plain LWE; Lu's Table~1 uses $q = 2^{\Theta(\sqrt{\nu})}$ and $q/\sigma = 2^{\Theta(\sqrt{\nu})}$.} \\
Kim~\cite{Kim26} (2026/3530) & Secret-key CP-ABE for unbounded circuits & Selective security, quasipolynomial hardness and superpolynomial ratio. \\
Nassar~\cite{Nas26} (2026/3555) & Succinct adaptive bounded-depth circuit KP-ABE & Witness encryption and LWE with superpolynomial modulus/ratio. \\
Wee~\cite{Wee26} (2026/3582) & Selective broadcast encryption & Square-root ciphertext overhead; restricted local predicates, not general circuit KP-ABE. \\
Shang--Shikata~\cite{SS26} (2026/3728) & Fully succinct adaptive broadcast encryption & Plain poly-ratio LWE; broadcast recipient-set membership only. \\
\textbf{Theorem~\ref{thm:main} (this work)} & \textbf{Adaptive $Q^0$ stateless public-key $\NCone$ KP-ABE} & \textbf{Plain poly-hard LWE with strictly polynomial $q = 3^{64h} < T^{102}$ and $q/\sigma = \Theta(T^{64\log_2 3}/n)$.} \\
\bottomrule
\end{tabularx}
\caption{Selected comparisons as of January~3, 2027. Security notions refer to the indicated results. The two highlighted rows compare specific instantiations.}
\label{tab:lit}
\end{table}

\subsection{Technical overview}\label{sec:overview}

Consider a successful decryption trial. A ternary witness $v$ supported on the labels selected by the ciphertext gives the identity
\[
  \sum_j v_j (A U_j - X E_j^x) = G.
\]
In the proof we change the seed law one key at a time. For a policy that rejects the challenge attribute, the selected seeds remain jointly uniform. This is the sole use of rejection (Lemma~\ref{lem:middle}). Once we have programmed \emph{all} keys, we need a different property: full column rank modulo $3$ across both values of every literal at once. We can then reverse the order of sampling, drawing short responses first and solving for $W$ without a trapdoor (Lemma~\ref{lem:sim-trial}). Rank on the selected columns alone would not suffice.

This distinction follows Lu's dual-system approach and randomized sharing matrix~\cite{Lu26} (Sections~2, 5, 7 and Appendix~D). The gate rule draws on Datta, Komargodski, and Waters~\cite{DKW21} (Section~4.2), as specialized to bits in~\cite{Lu26}. The binary decomposition and box sampler of Waters and Wu~\cite{WW26} (Sections~2 and~4) motivate our use of $G\,\dig(Y)=Y$. These are sources of ideas, not proof premises. Sections~\ref{sec:matrix} through~\ref{sec:planes} derive both seed laws and the simultaneous rank guarantee; Section~\ref{sec:short} gives the required sampling and norm bounds.

A smaller modulus leaves less room for decryption noise. The same norm bound must also control the shift in the trapdoor-free simulation. We meet both constraints as follows.
\begin{enumerate}
\item \emph{Paired noisy bit encodings with deferred choice (Sections~\ref{sec:encodings} and~\ref{sec:adaptive}).} In place of Lu's somewhere-equivocal PRF~\cite{Lu26}, we program two noisy encodings per seed bit. For each selected slot the ciphertext reveals a fresh side choice $c$, a binary secret $r_c$ and an offset $h_c$. Plain decision-LWE lets us change the undisclosed side. When the query comes first, we can fix the order of two complementary bits before choosing $c$. Lemma~\ref{lem:middle} treats both disclosure orders with the same pair of secrets per slot.
\item \emph{Boundary erasure guards with diagonal rank restoration (Section~\ref{sec:encodings}).} We exclude the $D_0$ residues on each side of each boundary, $0$ and $q$, modulo $2q$. A flagged slot erases its label for that trial. Diagonal rows appended to $M$ force the corresponding witness coordinates to zero. The remaining columns agree with their prescribed values. Together these facts give full column rank over $\Fthree$ for every hidden choice (Lemma~\ref{lem:erasure}) even when the per-bit erasure probability is not negligible.
\item \emph{Additive layered branching-program evaluation (Section~\ref{sec:eval}).} A deterministic binary branching program of width at most $256q$ reads each bit of a label once per coefficient. Multiplying digit matrices along a path would compound their norms with depth. Our backward recursion contributes one binary matrix per layer to a sum instead.
\item \emph{Trial-level inner-box simulation and correlated ciphertext noise (Sections~\ref{sec:short} and~\ref{sec:trapdoor-free}).} Rather than flood a secret-dependent shift by a superpolynomial margin, the simulator retries the whole trial on overflow. Counting inner-box preimages (Lemma~\ref{lem:sim-trial}) controls the law conditional on each adaptive history. Exhaustion adds to the error instead of making widths grow with $Q$. The correlated noise in $c_X = sX + eK$ lets us hash all columns jointly before attribute selection. The public payload column $u$ comes from the extra LWE sample.
\end{enumerate}

The common budget is $r b_0 g\le W_0$: additive evaluation bounds both decryption noise and the translation needed by the simulator. The reduction pays for $4Q\Gamma$ mask transitions and one final transition per challenge bit, not for guessing which attribute the client will choose. The bounds are asymptotic: even the smallest row of Table~\ref{tab:params} has a $1{,}522$-bit modulus.

\section{Parameters, LWE Assumption, and Notation}\label{sec:params}

We size the matrices for one trial, independently of the number of keys. All logarithms are base $2$, $\up(v) = 2^{\lceil\log_2 v\rceil}$, and $[j] = \{1,\ldots,j\}$. We use
\begin{equation}\label{eq:params}
\begin{aligned}
  H &= 8 \cdot 512^d, & a &= 20NH, & k_0 &= 26NH, & r_0 &= 66NH, \\
  T &= \up(2^{14} + n + \ell + 2 + r_0), & h &= \log_2 T, & z &= T^4, \\
  q &= 3^{64h}, & w &= \lceil\log_2 q\rceil, & g &= nw, & p &= 8g,\quad m = 9g, \\
  \lambda &= n + 128h, & J &= 4\lambda, & \delta &= 2^{-g}, & \eta &= 2^{-\lambda}, \\
  B &= n^2, & D_0 &= 2(m+1)B + 1, & S &= z^{12}, & W_0 &= z^4.
\end{aligned}
\end{equation}
Write $\Rring = \Zring/q\Zring$. Vectors and matrices are over $\Rring$ unless stated otherwise. We reduce short integer matrices modulo $q$ for ring operations. The message spacing is $\Delta = (q-1)/2$.

The single computational hypothesis concerns the two distributions
\begin{equation}\label{eq:lwe}
  [A \mid u] \gets \Rring^{n \times (m+1)}, \qquad
  \begin{cases}
    (sA + e,\; su + e_*) & \text{(noisy)}, \\
    (v,\; v_*) & \text{(uniform)},
  \end{cases}
\end{equation}
where the matrix $[A \mid u]$, the secret row $s \in \Rring^{1 \times n}$, and the alternative row $(v, v_*) \in \Rring^{1 \times (m+1)}$ are independently uniform. Each coordinate of $(e, e_*)$ is an independent sum of $n^2$ independent differences of two fair bits (equivalently $\mathrm{Bin}(2n^2, 1/2) - n^2$). Thus each error coordinate has exact mean $0$, variance $n^2/2$, standard deviation
\[
  \sigma = \frac{n}{\sqrt{2}} = \Theta(n),
\]
and deterministic support $[-B, B]$ with $B = n^2$. We assume that every probabilistic polynomial-time distinguisher has negligible advantage between the two distributions in~\eqref{eq:lwe} at the parameters~\eqref{eq:params}. The distinguisher receives only this uniform matrix and one response row. In particular it receives no auxiliary hints or preimages. Section~\ref{sec:gaussian} provides a separate discrete-Gaussian plain-LWE version of width $\Theta(n)$ over the same modulus $q$.

The inequalities $96h < w \le 102h$ follow from $2^{96} < 3^{64} < 2^{102}$ (the upper inequality follows from $3^{32} < 2^{51}$). Hence
\[
  z^{24} < q < T^{102}, \qquad \lambda \le g, \qquad \max(m+w+1,\, B,\, J,\, \ell+2,\, a,\, r_0,\, k_0) \le z,
\]
using $h \ge 15$, $n \ge 2$, $n \le T$, and $1020Th + 1 \le T^4$. In particular, $D_0 \le 5z^2$, $T < 2(2^{14} + n + \ell + 2 + 528 \cdot 1024^d)$, and both $q = T^{64\log_2 3}$ and $q/\sigma = \sqrt{2}\,T^{64\log_2 3}/n$ are strictly polynomial in $n$ whenever $\ell \le \poly(n)$ and $d \le c\log_2 n$. No power of $Q$ appears in any scheme parameter or modulus.

Define the literal label sets
\[
  \Sigma = ([\ell] \times \{0,1\}) \cup \{\top, \bot\}, \qquad
  \Sigma_x = \{(i, x_i) : i \in [\ell]\} \cup \{\top\}.
\]
At a leaf reading $x_i$, value $b$ is attached to $(i,b)$, with labels reversed for a negated literal. At a constant leaf the actual value belongs to $\top$ and the opposite value to $\bot$. Distinct leaf occurrences have separate seed positions. We pad each label to $a$ seed bits per trial. The resulting lengths are
\[
  b_0 = a(1 + m + w), \qquad \Gamma = |\Sigma| J a, \qquad \Gamma_x = (\ell+1) J a, \qquad
  t_0 = |\Sigma| J b_0, \qquad t_x = (\ell+1) J b_0.
\]
A \emph{slot} is one of the $\Gamma$ triples (label, trial, seed bit). Each slot has $1 + m + w$ input bits. Note that $b_0 \le z^2$, $\Gamma \le z^3$, and $t_0 \le z^4$.

The experiments use exact uniform draws; the algorithms have a finite coin budget. Binary matrices and boxes of power-of-two side length are sampled directly from fair bits. For any other uniform range of size $l > 1$ in an algorithm, draw $\lceil\log_2 l\rceil$ fair bits up to $2\lambda$ times, accepting the first integer strictly below $l$ and outputting $0$ on exhaustion, before any translation of the range (size $1$ uses no coins). On success, the accepted value is uniform by symmetry; each attempt fails with probability below $1/2$, so each capped draw differs from exact uniform by at most $\eta^2$ in total variation ($\TV$). Separate iteration caps for preimage sampling are analyzed in Sections~\ref{sec:short} and~\ref{sec:trapdoor-free}. Recall that $\TV$ on finite sets is half the $\ell_1$ mass difference, equals the maximum event probability gap, admits a maximal coupling agreeing with probability $1 - \TV$, cannot increase under a common randomized post-processing rule, and sums over adaptive sequential replacements.

\section{The Sharing Matrix Needed in One T\kern.32pt rial}\label{sec:matrix}

\begin{lemma}\label{lem:matrix}
From any policy $f$ (represented as a complete depth-$d$ binary formula with $N = 2^d$ leaves) one can construct $k \le k_0$ columns, a fixed vector $\beta \in \{0,1\}^k$, and a system of integer linear equations $Mv = 0$ with at most $r_0 - k$ rows (before adjoining $k$ erasure rows in Section~\ref{sec:encodings}). Every column depends on the seed of a single label, and every matrix entry lies in $\{-2, -1, 0, 1, 2\}$. Specifically, computing any single entry requires at most one parity of that label's seed, three specified seed bits, and public data. Moreover:
\begin{itemize}
\item Given independent fair seeds and any fixed accepting input $x$ ($f(x)=1$), with probability $1/2$ the selected seeds yield an efficiently computable ternary integer witness $v \in \{-1, 0, 1\}^k$ supported strictly on labels in $\Sigma_x$ such that
\begin{equation}\label{eq:witness}
  Mv = 0, \qquad \beta^{\mathsf{T}} v = 1 \qquad \text{over } \Zring.
\end{equation}
\item Given only $f$, an efficient sampler $\mathcal{Z}_f$ outputs correlated seeds such that for every fixed rejecting input $x$ ($f(x)=0$), the joint distribution on all selected seed positions ($\Sigma_x$) is exactly uniform, and on \emph{every} draw the entire matrix $M$ (spanning both values of every literal) has trivial kernel over $\Fthree$.
\end{itemize}
\end{lemma}

The proof of Lemma~\ref{lem:matrix} occupies Sections~\ref{sec:matrix} through~\ref{sec:planes}. We first propagate a signed relation down the formula. The difficulty is to force a trivial kernel even for the equations common to both wire values. Rank is over $\Fthree$, where $2$ is invertible; the witnesses in~\eqref{eq:witness} are integer vectors.

\subsection{Sharing a bit down a formula}\label{sec:sharing}

Each wire occurrence $i$ carries two bit strings $z_{i,0}, z_{i,1}$ of equal length. At the root these are single bits; the correlated sampler chooses $z_0$ uniformly at random and sets $z_1 = 1$. Write $\epsilon(b) = (-1)^b$. The root has one variable $w_*$ and two signed equations indexed by the root value $b \in \{0,1\}$:
\begin{equation}\label{eq:root-eq}
  w_* = \epsilon(z_b)\, w_*, \qquad w_* = \epsilon(z_b \oplus 1 \oplus b)\, w_*.
\end{equation}
When $b = 0$, the two signs disagree, forcing $w_* = 0$. When $b = 1$, the solution $w_* = 1$ exists if and only if $z_1 = 0$. Under the correlated law ($z_1 = 1$), at least one equation has sign $-1$ at \emph{both} values $b \in \{0,1\}$.

At every depth we maintain two classes of equations: public \emph{fixed} equations having at most three terms with integer coefficients of magnitude at most $2$, and \emph{signed} equations $p$ attached to a single current wire $i = e(p)$ of the form
\[
  w_R = \epsilon(a_{p,b})\, w_L, \qquad a_{p,b} = \ell_p(z_{i,b}, b, 1),
\]
where $\ell_p$ is an $\Ftwo$-linear form and the endpoints $w_L, w_R$ may coincide. A \emph{selection} chooses one bit value per wire. The \emph{common equations} are the fixed equations together with those signed equations satisfying $\Delta_p := a_{p,0} \oplus a_{p,1} = 0$, evaluated at their common sign.

Express the binary gate at wire $i$ on its first and second child bits $y, x' \in \{0,1\}$ as $f_i(y, x') = u_y \oplus d_y x'$, where $u_y = f_i(y,0)$ and $d_y = f_i(y,0) \oplus f_i(y,1)$. The correlated sampler draws a fresh uniform bit string $R_i$ of the parent seed length and defines the main child strings
\begin{equation}\label{eq:child-seeds}
  C_y = z_{i, u_y} \oplus d_y R_i, \qquad T_{x'} = R_i \oplus x'(z_{i,0} \oplus z_{i,1}).
\end{equation}
For every selection $(y, x')$, the recovered string $C_y \oplus d_y T_{x'}$ equals the parent string $z_{i, f_i(y,x')}$ at the gate output. This recovery rule also defines the parent string from arbitrary selected child seeds, and for fixed $(y, x')$ the map $(C_y, T_{x'}) \mapsto (C_y \oplus d_y T_{x'}, T_{x'})$ is a bijection. For any signed equation $p$ attached to wire $i$, set
\[
  P_p = \ell_p(T_{x'}, x', 0), \qquad H_p = \ell_p(C_y, u_y, 1).
\]
The two local exponents thus recover the parent exponent $H_p \oplus d_y P_p$. Under~\eqref{eq:child-seeds}, $P_p = P_p^0 \oplus x' \Delta_p$ with $P_p^0 = \ell_p(R_i, 0, 0)$. Whenever $\Delta_p = 0$, the quantity $H_p \oplus d_y P_p^0$ is constant in $y$ and equals $a_{p,0}$.

\subsection{A local selector}\label{sec:selector}

The two child strings belong to different wires. To implement the parent sign with equations that each read only one wire, we start with endpoints $A_L, A_R$ and signed copies $B_j = \epsilon(P_p) A_j$ ($j \in \{L,R\}$). We introduce two pairs of auxiliary variables $t_{\kappa, j}$ ($\kappa \in \{0,1\}$, $j \in \{L,R\}$) and impose the ten equations
\begin{equation}\label{eq:selector}
\begin{split}
  2 t_{\kappa, j} &= A_j + (-1)^\kappa B_j, \\
  t_{\kappa, j} &= \epsilon(P_p \oplus \kappa)\, t_{\kappa, j}, \\
  t_{\kappa, R} &= \epsilon(H_p \oplus \kappa d_y)\, t_{\kappa, L},
\end{split}
\end{equation}
with the third line included once for each $\kappa \in \{0,1\}$. The active pair $\kappa = P_p$ satisfies $t_{P_p, j} = A_j$, while the inactive pair vanishes. Hence the third line enforces the recovered signed relation $A_R = \epsilon(H_p \oplus d_y P_p) A_L$, extending any solution uniquely and preserving ternary integer values $\{-1,0,1\}$. When $\Delta_p = 0$, the active relation remains common and the second line kills both inactive variables. When $\Delta_p = 1$, the defining equation of $B_j$ can vary with $x'$ and disappear from the common system; Section~\ref{sec:common} adds the copy blocks needed to maintain full rank in the common system.

\section{Making the Common Equations Sufficient}\label{sec:common}

When a sign varies, the common system loses an equation but need not lose the constraint: it suffices to force both endpoints to zero. At each wire $i$ we keep a public list $\mathcal{E}_i$ containing all signed equations attached to $i$ (and possibly additional equations), together with a public variable list $\mathcal{V}_i$ containing all variables occurring in $\mathcal{E}_i$ (storing indices while retaining separate occurrences within each equation). Only the correlated sampler sees the marks $A_i \subseteq \mathcal{V}_i$. Let $J_i \subseteq \mathcal{E}_i$ consist of all fixed or common equations in $\mathcal{E}_i$ whose variable occurrences all lie in $A_i$. The marks satisfy two invariants:
\begin{enumerate}
\item Both endpoints of every varying ($\Delta_p = 1$) signed equation attached to $i$ lie in $A_i$.
\item The equations in $J_i$ force all variables of $A_i$ to zero over $\Fthree$.
\end{enumerate}
At the root, place both equations~\eqref{eq:root-eq} in $\mathcal{E}_0$ and mark $A_0 = \{w_*\}$; the common negative sign verifies both invariants.

\subsection{One full expansion}\label{sec:expansion}

Augment the second child's seed string from~\eqref{eq:child-seeds} by one bit $D_{iv}$ for each $v \in \mathcal{V}_i$ and one bit $B_{ip}$ for each $p \in \mathcal{E}_i$. In the correlated sampler, draw independent fair offsets $D_{iv}^0, B_{ip}^0$ and set
\begin{equation}\label{eq:extra-bits}
  D_{iv} = D_{iv}^0 \oplus x' [v \in A_i], \qquad B_{ip} = B_{ip}^0 \oplus x' [p \in J_i].
\end{equation}
The expansion retains all variables and fixed equations. It replaces the signed equations by the following blocks, with one equation per displayed equality:
\begin{itemize}
\item For every $v \in \mathcal{V}_i$, introduce $U_{iv}$ and impose
\begin{equation}\label{eq:u-def}
  U_{iv} = \epsilon(D_{iv})\, w_v.
\end{equation}
\item For every listed $p \in \mathcal{E}_i$, create a copy variable $V_{ip,j}$ for each term occurrence $j$ with old variable $w_v$ (including repeated occurrences) and impose
\begin{equation}\label{eq:v-def}
  V_{ip,j} = \epsilon(B_{ip})\, w_v, \qquad V_{ip,j} = \epsilon(B_{ip} \oplus D_{iv})\, U_{iv}.
\end{equation}
If $p$ is fixed, impose $p$ on the copied tuple $(V_{ip,j})_j$ with its original coefficients.
\item For each old signed equation $p$ attached to its owner wire $e=e(p)$, introduce $Q_{p,j}$ ($j \in \{L,R\}$) and include the \emph{base block}
\begin{equation}\label{eq:q-def}
  Q_{p,j} = \epsilon(P_p)\, w_v, \qquad Q_{p,j} = \epsilon(P_p \oplus D_{ev})\, U_{ev},
\end{equation}
together with the selector~\eqref{eq:selector} on $(w|_p, Q_p)$.
\item For every listing of an old signed equation $p$ in some $\mathcal{E}_i$, introduce $Z_{ip,j}$ ($j \in \{L,R\}$) and include
\begin{equation}\label{eq:z-def}
  Z_{ip,j} = \epsilon(P_p)\, V_{ip,j}, \qquad Z_{ip,j} = \epsilon(B_{ip})\, Q_{p,j},
\end{equation}
together with the selector~\eqref{eq:selector} on $(V_{ip}, Z_{ip})$. The \emph{copy block} for listing $(i,p)$ consists of~\eqref{eq:v-def} and its copied fixed equation (if $p$ is fixed), or~\eqref{eq:v-def}, \eqref{eq:z-def}, and the selector on $(V_{ip}, Z_{ip})$ (if $p$ is signed).
\end{itemize}

\emph{Selector ownership.} Both the base selector on $(w|_p,Q_p)$ and every copied selector on $(V_{ip},Z_{ip})$ read the children of $e=e(p)$, even when $i\ne e$. In~\eqref{eq:selector}, $H_p,d_y$ use the first child of $e$, and $P_p$ uses its second. In~\eqref{eq:q-def} both signs use the second child of $e$. In~\eqref{eq:z-def} the first sign uses that same child, but $B_{ip}$ uses the second child of the listing wire $i$, by~\eqref{eq:extra-bits}. Thus the wire indices in~\eqref{eq:child-seeds} through~\eqref{eq:v-def} distinguish the gate that selects a relation from the wire that masks the copy.

Each signed equation has the stipulated linear form since every Boolean function of one bit is affine. Under any selection, equations~\eqref{eq:u-def} through~\eqref{eq:z-def} are consistent by sign multiplication. Each copy block enforces the old equation scaled by a common sign. Thus a solution on the recovered parent seeds extends uniquely via copies, negations and zeros, preserving integer ternary witnesses.

Assign both children of wire $i$ the same public equation list: all equations~\eqref{eq:u-def} at $i$, all retained fixed equations and base blocks for members of $\mathcal{E}_i$, all copy blocks for listings at $i$, and \emph{every} copy block for every signed equation $p$ attached to $i$ (including listings belonging to other wires). Let both children's variable list contain the old $\mathcal{V}_i$ plus every variable appearing in this new equation list. This guarantees every signed equation attached to either child appears on its list.

\subsection{Propagation of the mark invariants}\label{sec:marks}

For example, at an AND root with $z_0=0$, $z_1=1$, $R=1$, the first root equation has $P_p=(1,0)$ and $H_p=(0,1)$. Its self-signs vary, so they cannot certify a zero. But $D_{ev}$ and $P_p$ both flip on a marked endpoint, leaving $P_p\oplus D_{ev}$ fixed. The second equation of~\eqref{eq:q-def} can therefore force $Q_{p,j}$ to zero. We first justify the old marks, then check that each varying sign has marked endpoints.

For either child of wire $i$, initialize the marked set as follows:
\begin{enumerate}
\item Mark the old $A_i$. For each signed $p \in J_i$, mark $Q_p$ and its active base selector pair $\kappa = P_p^0$. Because $p \in J_i$ is common ($\Delta_p = 0$), the first equation of~\eqref{eq:q-def} is common, the fixed selector equations identify the active pair with the old endpoints, and the active third line of~\eqref{eq:selector} is common with the old sign. Together with the retained fixed equations, this enforces the old $J_i$ on $A_i$, forcing all these marked variables to zero.
\item Mark $U_{iv}$ for all $v \in A_i$, all $V_{ip}$ for $p \in J_i$, and for signed $p \in J_i$ also $Z_{ip}$ and the active copied selector pair. For these pairs both $B_{ip}$ and $D_{iv}$ flip simultaneously, so the second equation of~\eqref{eq:v-def} is common and identifies $V_{ip,j}$ with $\epsilon(B_{ip}^0)\widetilde{U}_{iv}$, where $\widetilde{U}_{iv} = \epsilon(D_{iv}^0) U_{iv}$. Fixed copies hold directly; for signed members, the first equation of~\eqref{eq:z-def} is common and the active selector gives the old sign. Cancelling the shared sign $\epsilon(B_{ip}^0)$ enforces the old $J_i$ on $\widetilde{U}_i$, forcing all newly marked variables to zero without relying on~\eqref{eq:u-def}.
\end{enumerate}

We close the child's list under the following rule. If a fixed or common equation has exactly one distinct unmarked variable, mark it when its net coefficient is $\pm 1$ or $\pm 2$. Membership counts occurrences before cancellation. The coefficient is a unit over $\Fthree$, so the second invariant persists. Closure takes at most one step per variable.

We verify coverage of every varying equation (writing $\alpha = [v \in A_i]$ and $\gamma = [p \in J_i]$ for the relevant list):
\begin{itemize}
\item A varying~\eqref{eq:u-def} has $\alpha = 1$; a varying first~\eqref{eq:v-def} has $\gamma = 1$; their endpoints are initially marked. A varying second~\eqref{eq:v-def} requires $\alpha = 1$ and $\gamma = 0$ (since $\gamma = 1 \Rightarrow \alpha = 1$), so the common first~\eqref{eq:v-def} marks $V_{ip,j}$ from $w_v$.
\item A varying second~\eqref{eq:q-def} requires $\alpha = 1$ and $\Delta_p = 0$ at $e$ (since $\Delta_p = 1$ marks both old endpoints at $e$), so the common first~\eqref{eq:q-def} marks $Q_{p,j}$. A varying second~\eqref{eq:z-def} has $\gamma = 1$, so $Q_{p,j}$ and $Z_{ip,j}$ were already marked initially.
\item When $\Delta_p = 1$, consider the children of $e(p)$. Both old endpoints and their $U$-variables are marked, so the common second~\eqref{eq:q-def} marks $Q_p$. In every list containing $p$ its membership bit $\gamma$ is $0$ (as $p$ is not common), so the common first~\eqref{eq:v-def} marks $V$ from the old endpoints, and the common second~\eqref{eq:z-def} marks $Z$ from $Q$. Because all foreign copy blocks for $p$ were placed on the children's lists at $e(p)$, the fixed equations in~\eqref{eq:selector} mark all base and copied selector pairs. The varying selector signs belong to these same children, regardless of the listing wire. This covers both varying first equations of~\eqref{eq:q-def} and~\eqref{eq:z-def}.
\item When $\Delta_p = 0$, the self-signs in~\eqref{eq:selector} are common and the third line is common on the active pair, while the inactive self-signs force the inactive pair to zero even when the inactive third-line sign varies.
\end{itemize}

Thus both invariants propagate to the leaves. At the leaves, any solution of the common system satisfies every omitted varying equation (both endpoints are zero) and hence solves every selection. On a correlated draw, the recovered root is either rejecting or accepting with $z_1 = 1$, so~\eqref{eq:root-eq} forces $w_* = 0$; unique downward extension then forces every variable to zero.

\subsection{Seed laws and size growth}\label{sec:growth}

For any fixed rejecting input, the selected root bit $z_0$ is fair. Conditional on all old seeds at a level, the selected strings $T_{x'}$ in~\eqref{eq:child-seeds} and the selected extra bits in~\eqref{eq:extra-bits} are fresh independent fair bits across all gates, and the selected first-child strings $C_y$ are determined by $(T_{x'}, z_{i, f_i(y,x')})$ via the bijection of Section~\ref{sec:sharing}. Induction yields exact joint uniformity of all selected leaf bits. Conversely, independent fair selected leaf bits recover a uniform root bit by the same bijections (discarding extra bits); for an accepting input, \eqref{eq:root-eq} admits $w_* = 1$ with probability exactly $1/2$, extending downward to a ternary integer witness.

To bound growth we count list memberships as well as equations. The weight is the sum of the counts of global variables, global equations, wires, seed positions (counting one value per wire), variable-list memberships $V$, and equation-list memberships $E$. Initially this weight is $8$. A base block adds $6$ variables and $14$ equations; a copy block adds at most $8$ variables and $18$ equations. Thus the new variable-plus-equation count is at most the old count plus $20$ times the old signed equation count plus $2V + 26E$. New equation memberships are at most $2V + 100E$ (a listed base block adds at most $28$ memberships; a copy block at most $72$). New variable memberships are at most $2V$ plus three times the new equation memberships. Wires double, and seed positions grow to at most twice the old count plus $V + E$. Summing yields a per-level factor of at most $512$, so the final leaf weight is at most $H = 8 \cdot 512^d$. Storing linear forms as explicit bit masks makes all steps, including mark closure, run in $\poly(H)$ time.

\section{F\kern.32pt rom Equations to Columns Depending on a Single Label}\label{sec:planes}

The common system has trivial kernel, but a column may still depend on several labels. To separate them we make a variable vector $m_{ib}$ for each leaf occurrence $i \in [N]$ and value $b \in \{0,1\}$. Impose all fixed leaf equations separately on each $m_{ib}$. For each signed leaf equation $p$ attached to leaf $j$, with left/right coordinate projections $l, r'$ and sign $s_b \in \{+1,-1\}$ at $(j,b)$, impose
\begin{equation}\label{eq:direct-leaf}
  r'(m_{jb}) = s_b\, l(m_{jb}).
\end{equation}
We must also enforce the selected sign $s_b$ on every other selected vector $m_{i a'}$ ($i \ne j$).

For each pair $(i, p)$ with $i \ne j$, use a dedicated affine plane over $\Ffour = \Ftwo[t]/(t^2 + t + 1)$ (whose nonzero inverses are $1^{-1} = 1$, $t^{-1} = t+1$, $(t+1)^{-1} = t$). The plane indexes balance equations. We use lines $Y = cX + b'$ with left slopes $c \in \{0,1\}$ and right slopes $c \in \{t, t+1\}$; any left line and right line intersect in a unique point by subtraction. Each left value $a' \in \{0,1\}$ receives two lines, one per sign $s \in \{+1, -1\}$, and each right value $b \in \{0,1\}$ receives one line of sign $s_b$. Each line takes $1$ slope bit and $2$ intercept bits from the seed of its own label/value, and carries four weight variables indexed by $X \in \Ffour$. Writing $u_{a', s}$ for the sum of the four weights on left line $(a', s)$ and $v'_b$ for the sum on right line $b$, impose
\begin{equation}\label{eq:plane-sums}
  u_{a', +} + u_{a', -} = l(m_{i a'}), \qquad
  u_{a', +} - u_{a', -} = r'(m_{i a'}), \qquad
  v'_b = l(m_{j b}).
\end{equation}
At every sign $s \in \{+1, -1\}$ and every point $(X, Y) \in \Ffour^2$, impose equality between the sum of left weights at $(X,Y)$ of sign $s$ and the sum of right weights there (with empty sums equal to $0$), retaining all $32$ balance rows even when empty. Each weight column belongs exclusively to the label of its line, and its point and sign identify a single balance row, so every matrix entry depends on at most one seed parity and three line bits (combining repeated endpoints in~\eqref{eq:direct-leaf}). The vector $\beta$ picks both copies of $w_*$ ($b = 0, 1$) at one fixed leaf.

On an accepting input where Section~\ref{sec:growth} yields a witness, place that extended ternary witness into every selected $m_{i, b_i}$ and zeros into unselected vectors; for each $(i,p)$, place the shared left endpoint value on both lines at the unique intersection of the selected right line and the matching-sign selected left line, with zeros elsewhere. This satisfies~\eqref{eq:direct-leaf}, \eqref{eq:plane-sums}, and all balances over $\Zring$, uses only selected bits, and gives $\beta^{\mathsf{T}} v = 1$.

For correlated seeds, conditional on the leaf seeds of Section~\ref{sec:common}, sample independently for each pair $(i,p)$ and each sign $s \in \{+1, -1\}$:
\begin{itemize}
\item If at least one right value $b$ has sign $s_b = s$, choose a uniform point $(X^*, Y^*) \in \Ffour^2$, independently assign the two left slopes $\{0,1\}$ to $a' \in \{0,1\}$ and the two right slopes $\{t, t+1\}$ to $b \in \{0,1\}$ by uniform bijections, and pass every line of sign $s$ through $(X^*, Y^*)$ using its assigned slope.
\item If no right value has sign $s$, pick one fair left slope $c \in \{0,1\}$ and uniform intercept $b' \in \Ffour$, and assign intercepts $b'$ and $b' + 1$ to $a' = 0, 1$, making the two left lines disjoint.
\end{itemize}
For any fixed selection, on the matching sign the two selected slopes are independent uniform in their respective pairs, and given those slopes the point-to-intercepts map is bijective by unique intersection; the opposite-sign selected left line is independently uniform. Because this conditional law does not depend on the earlier leaf signs, Section~\ref{sec:growth} yields exact joint uniformity of all selected bits on rejection, preserved under independent padding.

Consider a kernel vector modulo $3$ on any correlated draw. At an absent right sign the left lines are disjoint, so their weights occur alone in the balance rows and vanish. At a present sign, all lines have distinct slopes and concur at $(X^*, Y^*)$, so every weight outside $(X^*, Y^*)$ is alone in its balance row and vanishes. For any common signed equation $p$, the opposite sign is absent, so~\eqref{eq:plane-sums} forces $r'(m_{i a'}) = s l(m_{i a'})$ on both copies at every other leaf $i \ne j$. Together with~\eqref{eq:direct-leaf} and the fixed rows, every $m_{ib}$ solves the common leaf system and hence vanishes by Section~\ref{sec:marks}. Equation~\eqref{eq:plane-sums} then forces $u_{a',+} = u_{a',-} = 0$ (as $2$ is invertible in $\Fthree$) and $v'_b = 0$, leaving at most one surviving weight per line, which must also vanish. (At $N = 1$, there are no pairs $i \ne j$ and~\eqref{eq:direct-leaf} suffices directly.)

If the leaf system of Section~\ref{sec:common} has $v'$ variables, $e'$ equations, $s'$ signed equations, and $a'$ seed positions (counting one value per wire), then the numbers of columns, rows prior to erasure augmentation, and unpadded seed bits (counting \emph{both} values) are
\begin{equation}\label{eq:counts}
  k = 2Nv' + 24(N-1)s', \qquad r' = 2Ne' + 36(N-1)s', \qquad 2a' + 18(N-1)s'.
\end{equation}
Indeed there are $2N(e'-s')$ fixed rows, $2s'$ direct signed rows, and $38(N-1)s'$ plane rows ($32$ balance plus $6$ sum rows per plane), with $6$ lines, $24$ weights, and $18$ seed bits per plane. (Here $r'$ denotes the row count, distinct from the projection in~\eqref{eq:direct-leaf}.) Thus $k \le k_0$, $r' + k \le r_0$, and the bit count is at most $a$. Concatenating each label's bits in a fixed order and padding to $a$ bits per label completes the proof of Lemma~\ref{lem:matrix}.

\section{Reading and Programming One Bit}\label{sec:encodings}

The real and programmed strings use the same reading rule. The \emph{real} input string for a slot consists of a fair side choice $c \in \{0,1\}$, a uniform binary column $r_c \in \{0,1\}^m$, and a uniform offset $h_c \in \Rring$ written in $w$ bits. The \emph{real} function string for that slot consists of two independent uniform pairs
\[
  (v_l, b_l) \in \Rring^{1 \times m} \times \Zring/(2q)\Zring, \qquad l \in \{0,1\}.
\]
Writing $2y$ for the well-defined even residue modulo $2q$ of $y \in \Rring$, compute the least nonnegative residue
\begin{equation}\label{eq:read}
  y = b_c - 2(v_c r_c + h_c) \pmod{2q}.
\end{equation}
Extract the raw bit $\lfloor y/q \rfloor \in \{0,1\}$, and raise an \emph{erasure flag} unless
\[
  y \in [D_0,\, q - 1 - D_0] \;\cup\; [q + D_0,\, 2q - 1 - D_0]
\]
(integer intervals include endpoints). A label is declared \emph{erased} for a trial if any of its $a$ slots in that trial is flagged (including padding). Form the sharing matrix of Lemma~\ref{lem:matrix} from the raw bits, and append $k$ rows forming the diagonal matrix with $1$ on every column belonging to an erased label and $0$ elsewhere. Denote the augmented matrix again by $M$, with $r = r' + k \le r_0$ rows. Honest decryption skips any trial having a selected erasure; without selected erasures, any witness solving~\eqref{eq:witness} satisfies the augmented system as well.

Only the proof uses the \emph{programmed} rule. Independently for every slot and side $l \in \{0,1\}$, sample uniform $F_l \in \Rring^{n \times m}$, binary $r_l \in \{0,1\}^m$, and offset $h_l \in \Rring$, and set $u_l = F_l r_l$. Sample an independent fair choice $c \in \{0,1\}$ per slot, independently of both sides. This two-side state is fixed across all queries; only $(c, r_c, h_c)$ for selected labels $\Sigma_x$ is ever disclosed at the challenge. To encode a bit $z_l \in \{0,1\}$ on side $l$, draw fresh independent $(s, e, e_*)$ as in~\eqref{eq:lwe}, uniform $j \in \{0, \ldots, q-1\}$, and a fair bit $d' \in \{0,1\}$, and output
\begin{equation}\label{eq:prog}
  v_l = s F_l + e, \qquad b_l = 2(s u_l + e_* + h_l) + j + d' + q z_l \pmod{2q},
\end{equation}
with independent coins on the two sides. An \emph{ordinary programmed query} samples $\mathcal{Z}_f$ independently per trial and encodes each resulting bit on \emph{both} sides. This state has no role in the real public algorithms.

\begin{lemma}[Bounded errors and erasure]\label{lem:erasure}
Every unflagged read of~\eqref{eq:prog} via~\eqref{eq:read} equals the prescribed bit $z_c$ on side $c$. In every ordinary programmed query, the augmented matrix $M$ has full column rank modulo $3$ in every trial, for all realizations of the hidden side choices.
\end{lemma}

\begin{proof}
The secret term cancels when we substitute~\eqref{eq:prog} into~\eqref{eq:read}, leaving
\[
  y \equiv j + q z_c + d' + 2(e_* - e r_c) \pmod{2q}.
\]
The perturbation $d' + 2(e_* - e r_c)$ has magnitude at most $1 + 2(m+1)B = D_0$. Starting from $j + q z_c$ in the half $[q z_c, q z_c + q - 1]$, a shift of magnitude at most $D_0$ cannot enter the retained interior of the opposite half. Thus every nonerased label recovers all its prescribed bits exactly. In any kernel vector of the augmented matrix $M$ over $\Fthree$, the $k$ diagonal erasure rows force all erased-label columns to zero; the remaining columns form a subset of the correlated matrix of Lemma~\ref{lem:matrix}, which has full column rank modulo $3$, so all remaining coordinates vanish as well.
\end{proof}

The two mask transitions use different sources of uniformity modulo $2q$. Both identities hold when the coins are drawn, not necessarily after a function of them has been observed.
\begin{enumerate}
\item Given the prior state (even the secret of side $c$), a fresh fair $z_c$ and independent uniform $j\in\{0,\ldots,q-1\}$ make $j+qz_c$ uniform: the two values of $z_c$ select disjoint halves of equal size.
\item For a fixed encoded bit, fresh uniform $v_*\in\Rring$ and independent fair $d'$ give uniform $2v_*+d'\pmod{2q}$. Parity recovers $d'$, then division by two recovers $v_*$ modulo $q$.
\end{enumerate}

\section{Short Relations, Sampling, and Additive Evaluation}\label{sec:short}

The issuer needs short preimages before seeing the input. The key holder needs short openings once the input is known. Binary decomposition controls both norms.

\subsection{Digits, trapdoor, and uniformity}\label{sec:digits}

Let $G = I_n \otimes (1, 2, \ldots, 2^{w-1}) \in \Rring^{n \times g}$, and let $\dig(Y)$ stack the binary representations of least nonnegative residues so that $G\,\dig(Y) = Y$. To generate $A$ with a trapdoor, sample uniform $A_0 \in \Rring^{n \times p}$ and uniform binary $P \in \{0,1\}^{p \times g}$, and set
\[
  A = [A_0 \mid G - A_0 P], \qquad T_A = \begin{pmatrix} P \\ I_g \end{pmatrix}, \qquad A T_A = G.
\]
For any binary digit column $d$, every entry of $T_A d$ lies in $[0, g]$.

For uniform $F \in \Rring^{n \times l}$ and independent uniform binary $b \in \{0,1\}^l$, let $d(F)$ denote the $\TV$ distance of $Fb$ from uniform over $\Rring^n$ given $F$. Then
\begin{equation}\label{eq:lhl}
  \mathbb{E}[d(F)] \le \tfrac{1}{2}\sqrt{q^n / 2^l}.
\end{equation}
Indeed, distinct binary columns differ in a coordinate equal to $\pm 1$ (a unit in $\Rring$), so their images collide with probability $q^{-n}$; summing over pairs bounds the expected $\ell_2^2$ distance from uniform by $2^{-l}$, and Cauchy--Schwarz over $\Rring^n$ and then $F$ gives~\eqref{eq:lhl}. Conditioning on $A_0$ and replacing the $g$ columns of $A_0 P$ sequentially shows that the marginal law of $A$ is within $g 2^{-7g/2}/2 \le \delta$ of uniform.

Call an $n$-row matrix $F$ \emph{regular} if $q^n d(F) \le \delta$. For $l \ge p$, Markov's inequality and~\eqref{eq:lhl} bound the irregularity probability by $2^{-3g/2}/2 \le \delta$. For any regular $F$ and an independent column uniform in a translated integer box of even side length, partitioning the box into translated binary cubes shows that \emph{every} output target mass lies in $q^{-n}[1-\delta, 1+\delta]$ simultaneously.

We also need leftover hashing while retaining a fixed error row $e \in \Rring^{1 \times m}$ sampled independently of a uniform $A \in \Rring^{n \times m}$. Replacing $(Ab, eb)$ by $(u', eb)$ with independent uniform $u' \in \Rring^n$ costs in expectation over $A$ at most
\begin{equation}\label{eq:lhl-leak}
  \tfrac{1}{2}\sqrt{q^{n+1}/2^m} \le \delta.
\end{equation}
Indeed, conditioning on $eb = y \in \Rring$ (fiber size $N_y > 0$) gives expected distance at most $\tfrac{1}{2}\sqrt{q^n / N_y}$; weighting by $N_y / 2^m$ and applying Cauchy--Schwarz ($\sum_y \sqrt{N_y} \le \sqrt{q 2^m}$) yields~\eqref{eq:lhl-leak}. Across independent columns the conditional costs add.

\subsection{The real preimage sampler}\label{sec:real-sampler}

Define the integer boxes $O = [0, S-1]$ and $I = [W_0, S - 1 - W_0]$. Given a target column $y \in \Rring^n$, run up to $\lambda$ independent attempts:
\[
  b \gets O^m, \qquad a' = b + T_A \dig(y - Ab),
\]
accepting the first $a' \in I^m$ and returning the final attempt on exhaustion (using independent coins per target column). Even on exhaustion, $Aa' = y$ and $\|a'\|_\infty \le 2S$. For any inner preimage $a' \in I^m$ with $Aa' = y$, the starting points mapping to $a'$ are precisely $b = a' - T_A \dig(v)$ for $v \in \Rring^n$, all lying in $O^m$ because $g \le W_0$, with $v = y - Ab$ uniquely recovered. Thus every inner preimage has exactly $q^n$ preimages in $O^m$, so conditional on acceptance, $a'$ is exactly uniform on the inner fiber. For regular $A$, a single attempt succeeds with probability at least
\[
  (1 - \delta)(1 - 2W_0/S)^m \ge (1 - \delta)(1 - 2m W_0/S) \ge \tfrac{1}{2},
\]
so the $\lambda$-capped law is within $\eta = 2^{-\lambda}$ in $\TV$ of the uniform inner-fiber distribution. No regularity test is performed by the algorithm.

\subsection{Evaluating a share via an additive branching program}\label{sec:eval}

Index all $t_0$ input bits by $\nu \in [t_0]$, associating to each a public matrix $D_\nu \in \Rring^{n \times g}$. For a full bit string $t \in \{0,1\}^{t_0}$, set
\[
  X_{\mathrm{all}} = [D_\nu - t_\nu G]_{\nu \in [t_0]},
\]
while an actual ciphertext uses only the restriction $X$ to the $t_x$ selected bits (noncanonical bit blocks are parsed as binary integers reduced modulo $q$ whenever required).

In one trial, draw $r$ matrices $W_1, \ldots, W_r \in \Rring^{n \times g}$ and define
\begin{equation}\label{eq:Hj}
  H_j = \beta_j G + \sum_{i=1}^r M_{ij}(t) W_i, \qquad 1 \le j \le k.
\end{equation}
The key holder sees the paired masks in the function string. The issuer must compute $P_j \in \Rring^{n \times g}$ \emph{without} knowing $t$, such that given the input bits for column $j$'s label, anyone can compute an integer matrix $E_j$ supported only on that label's bit blocks satisfying
\begin{equation}\label{eq:Ej}
  X_{\mathrm{all}} E_j = P_j - H_j, \qquad \|E_j\|_1 \le r b_0 g,
\end{equation}
where $\|\cdot\|_1$ denotes the maximum absolute column sum.

To evaluate coefficient $M_{ij} \in [-2, 2]$, scan the $b_0$ bits of column $j$'s label in this trial in slot order. Within each slot, read $c$, then the $m$ bits of $r_c$, then the $w$ bits of $h_c$. Starting at $b_c$, subtract $2v_{c,l}$ or $2 \cdot 2^l$ modulo $2q$ whenever the corresponding bit is $1$ (offset bits ordered from least significant). At each slot boundary, extract the raw bit and erasure flag via~\eqref{eq:read}. Across slots maintain only the cumulative erasure OR bit, the required seed parity bit, and at most three specified raw bits (public constants, step index, and line indices are fixed by the layer). By Lemma~\ref{lem:matrix} and the diagonal erasure augmentation, this deterministic layered binary branching program computes $M_{ij}$ with width at most $256q$ (counting the side bit, current residue modulo $2q$, and the $5$ tracked bits).

Place $M_{ij} W_i$ at each terminal state and work backward layer by layer: at a node reading bit $\nu$ with child matrices $Y_0, Y_1 \in \Rring^{n \times g}$, set
\[
  L = \dig(Y_1 - Y_0), \qquad Y = Y_0 + D_\nu L.
\]
Then $Y - Y_{t_\nu} = (D_\nu - t_\nu G) L$. Summing along the path selected by $t$, the root minus terminal equals $X_{\mathrm{all}}$ times the sum of binary digit matrices placed in their respective bit blocks. The path identity involves a sum, not a product: each of the $b_0$ steps contributes at most $g$ to any column sum. Summing roots over $i \in [r]$ and adding $\beta_j G$ gives $P_j$ without reading $t$. Summing path digit matrices over $i \in [r]$ gives $E_j$ satisfying~\eqref{eq:Ej}. For a selected label, restricting the rows of $E_j$ to the $t_x$ supplied bits yields $E_j^x$ satisfying $X E_j^x = P_j - H_j$.

\section{Algorithms and Correctness}\label{sec:scheme}

All algorithms take the public key as input. Order labels, trials, seed positions, and bits lexicographically (with $\top, \bot$ after ordinary literals, and the order of Section~\ref{sec:eval} inside each slot). Public formula lists use creation order (left child first, left endpoint first, bit $0$ before bit $1$, and least significant bit first for binary integers). Algorithms check public lengths, policy syntax, and canonical encodings, rejecting malformed inputs; game legality checks belong to the challenger.

\paragraph{Setup.}
Generate $(A, T_A)$ as in Section~\ref{sec:digits}. Sample independent uniform $u \in \Rring^n$ and $D_\nu \in \Rring^{n \times g}$ for all $\nu \in [t_0]$. Publish $\mathrm{mpk} = (A, u, \{D_\nu\}_{\nu \in [t_0]}, n, \ell, d)$ and retain $\mathrm{msk} = P$ (with access to $\mathrm{mpk}$).

\paragraph{Key generation ($\mathrm{KeyGen}(\mathrm{msk}, f)$).}
Include the policy $f$. Sample independent real paired masks $(v_l, b_l)$ (Section~\ref{sec:encodings}) for every slot. For each trial in $[J]$, draw uniform $W = [W_1 \mid \cdots \mid W_r] \in \Rring^{n \times rg}$, compute $P_1, \ldots, P_k$ by Section~\ref{sec:eval}, and sample $U_j$ satisfying $A U_j = P_j$ via the real sampler of Section~\ref{sec:real-sampler}. Output the policy, paired masks, $W$, and all $U_j$. Key generation is completely stateless, with no trial selection or shared state across calls.

\paragraph{Encryption ($\mathrm{Enc}(\mathrm{mpk}, x, \mu)$).}
Include $x$ and fresh real input strings $(c, r_c, h_c)$ for every selected slot ($\Sigma_x$). Form $X$. Sample $(s, e, e_*)$ as in~\eqref{eq:lwe} and an independent uniform binary matrix $K \in \{0,1\}^{m \times t_x g}$. Output $x$, the selected input strings, and
\begin{equation}\label{eq:ct}
  c_A = sA + e, \qquad c_X = sX + eK, \qquad c_* = su + e_* + \Delta \mu.
\end{equation}
The binary matrix $K$ is discarded after encryption.

\paragraph{Decryption ($\mathrm{Dec}(\mathrm{sk}_f, \mathrm{ct})$).}
If $f(x) = 0$, output $\bot$. Read all selected slot seeds via~\eqref{eq:read}, skipping any trial containing a selected erasure. Recover the root bit and select the first trial admitting a witness $v$ in Section~\ref{sec:planes} (output $\bot$ if none exists). On that trial compute
\[
  \widehat{G} = \sum_{j : v_j \ne 0} v_j (c_A U_j - c_X E_j^x), \qquad
  \widehat{\mu} = \round\big(c_* - \widehat{G}\,\dig(u)\big),
\]
rounding to the closer of $0$ and $\Delta$ in cyclic distance modulo $q$ (breaking ties toward $0$).

\paragraph{Correctness proof.}
Once decryption finds a witness, rounding cannot fail. For the noiseless component, equations~\eqref{eq:witness}, \eqref{eq:Hj}, and~\eqref{eq:Ej} give
\[
  \sum_{j : v_j \ne 0} v_j (sA U_j - sX E_j^x) = s \sum_{j : v_j \ne 0} v_j H_j = s G.
\]
Each entry of $eK$ has magnitude at most $mB$. Including the fallback bound $\|U_j\|_\infty \le 2S$ of Section~\ref{sec:real-sampler} and every supported encryption-error realization, the total scalar decryption noise is deterministically bounded by
\begin{equation}\label{eq:dec-noise}
  b_{\mathrm{dec}} = B + k g \big(2m B S + m B r b_0 g\big) \le 4 z^{16}, \qquad 8 b_{\mathrm{dec}} < q.
\end{equation}
Indeed, each $e U_j$ contributes at most $2mBS$, each $eK E_j^x$ contributes at most $m B r b_0 g$, at most $k$ nonzero terms occur, $\dig(u)$ has at most $g$ ones, and $r b_0 g \le z^4$ gives $B + z^2(2 z^{14} + z^6) \le 4 z^{16}$. Because the two centers $0$ and $\Delta = (q-1)/2$ have cyclic separation $(q-1)/2 > 2 b_{\mathrm{dec}}$, decryption is exact on any witness-bearing trial.

It remains to bound the probability of finding no such trial. Fix any honest key, including its paired masks, and any accepting attribute $x$. Under exact uniform encryption coins, conditional on $(c, r_c)$ in each selected slot, the independent uniform offset $h_c \in \Rring$ makes~\eqref{eq:read} uniform over one parity class of $q$ residues modulo $2q$. Consequently the raw bit has bias at most $1/(2q)$ from fair, and the erasure probability is at most $4D_0/q$. Across distinct selected slots the coins are independent. Conditioning on nonerasure could change the raw-bit law. Instead, we couple the \emph{unconditioned} vector to independent fair bits, with disagreement probability at most $(\ell+1)a/(2q)$. A separate union bound for erasures gives per-trial failure probability at most
\[
  \tfrac{1}{2} + (\ell+1) a (4 D_0 + 1) / q \le \tfrac{3}{4},
\]
since $(\ell+1) a (4 D_0 + 1) / q \le z^2 (20 z^2 + 1) / z^{24} < 1/4$. Independence across the $J = 4\lambda$ trials yields failure probability at most $(3/4)^{4\lambda} \le \eta$. Encryption executes at most $z^{12}$ nonbinary range draws, contributing at most $z^{12} \eta^2 \le \eta$ in $\TV$. Thus the total honest decryption error is at most $2\eta = 2^{1-\lambda}$, uniformly over every fixed honest key and accepting attribute.

\section{Changing the F\kern.32pt unction Strings Adaptively}\label{sec:adaptive}

To change one key, we keep the trapdoor and change only the paired masks. For now uniform draws are exact, but preimage sampling remains capped. Fix a challenge bit $b \in \{0,1\}$ and presample both sides of the programmed state in Section~\ref{sec:encodings}. Setup still uses the real trapdoor $T_A$ and independent uniform $D_\nu$. The challenge discloses the presampled strings for $\Sigma_x$ and uses~\eqref{eq:ct} as usual. The issuer completes each key with uniform $W$ and the real trapdoor sampler using $T_A$. Given the public matrices, policy, paired masks and $T_A$, it needs neither the hidden choices $c$ nor either side's $(r_l, h_l)$.

For $i = 0, \ldots, Q$, define hybrid game $G_i$ to answer the first $i$ key queries (in chronological order) with ordinary programmed strings (Section~\ref{sec:encodings}) and all subsequent queries with real independent uniform function strings, preserving all abort conventions. In $G_0$, presampling the input strings is distributionally identical to the real game. The change from $G_{i-1}$ to $G_i$ affects only query $i$. It requires neither a guess of $x$ nor a routing event.

\subsection{T\kern.32pt wo elementary transitions}\label{sec:elem-trans}

Only the undisclosed side lets us prescribe the bit directly.

\paragraph{T\kern.32pt ransition~1 (chosen side with fresh fair bit).}
Suppose the chosen sides encode independent fair bits and the other sides are uniform pairs. By the first uniformity identity of Section~\ref{sec:encodings}, the chosen $b_c$'s are independent uniform over $\Zring/(2q)\Zring$ even conditional on the state, prior transcript, and newly generated $v_c$'s (the fresh fair bits are never reused). Only the vector remains to be changed. Switching one slot's $v_c$ from uniform to $s F_c + e$ costs one signed gap for~\eqref{eq:lwe}. From the outset the reduction uses the first $m$ challenge columns as $F_c$, ignoring the last column. It samples $r_c, h_c$ normally and uses the first $m$ response entries as $v_c$. Every other use of $F_c$ (including earlier programmed queries) is generated locally using known $r_c$, and the input string can be disclosed even if the challenge precedes query $i$.

\paragraph{T\kern.32pt ransition~2 (undisclosed side with prescribed target bit).}
Fix a slot with undisclosed side $1-c$. We compare a uniform pair on side $1-c$ at query $i$ with the encoding~\eqref{eq:prog} of a prescribed bit. The bit may depend on other slots but is sampled before generating either side and without using $r_{1-c}$. At both endpoints we replace $u_{1-c} = F_{1-c} r_{1-c}$ by an independent uniform column from the outset, including for earlier queries. Because the undisclosed binary column $r_{1-c}$ has no other use, each endpoint incurs $\TV$ cost at most $\delta$ by~\eqref{eq:lhl}, even with adaptive policy choices. This lets us embed the full challenge matrix of~\eqref{eq:lwe} as $[F_{1-c} \mid u_{1-c}]$ and answer all other queries locally. At query $i$ we set $v_{1-c}$ to the first $m$ response entries and use the last entry in place of $s u_{1-c} + e_*$ in~\eqref{eq:prog}. A noisy input yields the prescribed encoding; a uniform input yields an exactly uniform pair by the odd-modulus bijection $2v_* + d'$ of Section~\ref{sec:encodings}. This transition costs one signed LWE gap and total statistical error at most $2\delta$, restoring $u_{1-c} = F_{1-c} r_{1-c}$ afterward.

\subsection{The middle identity}\label{sec:middle}

At query $i$, experiments $E_0, E_1$ use the original state ($u_l = F_l r_l$ on both sides) and agree with $G_{i-1}/G_i$ elsewhere. In $E_0$ the fresh vector $Z$ consists of independent fair bits; in $E_1$ we draw $Z$ from $\mathcal{Z}_f$ independently per trial. Both encode $Z_j$ on side $c_j$ and $\overline{Z}_j$ on side $1 - c_j$ by~\eqref{eq:prog} in each slot $j$.

\begin{lemma}\label{lem:middle}
The output distributions of $E_0$ and $E_1$ are identical.
\end{lemma}

\begin{proof}
Only the orientation $o_j = Z_j \oplus c_j$ determines the order: side $l \in \{0,1\}$ encodes $o_j \oplus l$. Fix both sides except for the choices $c$. Other programmed queries encode equal bits on both sides with fresh coins, so they use $c$ only through prior client messages. Setup and trapdoor key completion do not use the choices.

\emph{Case~1: query $i$ precedes the challenge.} Prior to query $i$, the choices $c$ have never been used. For any fixed policy $f$, the joint distribution of $(o, Z)$ factors as uniform $o$ times the prescribed law of $Z$, so we may equivalently draw uniform $o$ at query $i$ and defer sampling $Z$ and setting $c = o \oplus Z$ until the challenge. All messages up to the choice of $x$ depend only on $o$ and the two sides. If the challenge is legal ($f(x) = 0$), Lemma~\ref{lem:matrix} guarantees that the restriction of $Z$ to the selected positions $\Sigma_x$ is jointly uniform in both $E_0$ and $E_1$. Hence the selected choices $c|_{\Sigma_x}$ have the exact same law conditional on $o$ and both sides. The undisclosed choices need not be independent given $o$. For instance, at an AND root rejecting $00$, the unused main seeds satisfy $C_1=z_0\oplus R$ and $T_1=R\oplus z_0\oplus1$ by~\eqref{eq:child-seeds}. Thus $C_1\oplus T_1=1$, fixing the XOR of the two corresponding choices given their orientations. Only the selected projection matters. An illegal challenge yields score $0$ in both experiments.

\emph{Case~2: the challenge precedes query $i$.} Condition on both sides, the entire preceding transcript, and the disclosed selected choices $c|_{\Sigma_x}$. No earlier reply used the choices outside $\Sigma_x$, so these remain independent fair bits before query $i$. For the now-fixed legal policy $f$ (rejecting $x$), the fresh selected coordinates $Z|_{\Sigma_x}$ are jointly uniform in both $E_0$ and $E_1$, hence so is $o|_{\Sigma_x}$. The independent fair unused choices outside $\Sigma_x$ one-time pad \emph{all} remaining coordinates of $Z$, independently of $Z|_{\Sigma_x}$ even when $Z$ is correlated. Thus the entire vector $o$ is uniform in both experiments, and all subsequent replies depend solely on the resulting history.

If query $i$ is never reached or the game aborts earlier, both experiments agree by shared prefix and scoring rules.
\end{proof}

\subsection{Four-pass hybrid and cost}\label{sec:four-pass}

Table~\ref{tab:four-pass} traces one query from $G_{i-1}$ to $G_i$. Here $U$ denotes independent fair bits, $Z$ correlated seeds from $\mathcal{Z}_f$, and $\overline{(\cdot)}$ bitwise complement. Each pass changes one slot at a time in fixed order; unused slots cost $0$:
\begin{enumerate}
\item \emph{Pass~1 ($G_{i-1} \to$ after pass~1):} encode $U$ on the chosen sides by $\Gamma$ applications of Transition~1. The other sides stay uniform.
\item \emph{Pass~2 ($\to E_0$):} regenerate the chosen encodings with explicit $U$ (exact by the first uniformity identity of Section~\ref{sec:encodings}) and switch undisclosed sides from uniform to encodings of $\overline{U}$ via $\Gamma$ applications of Transition~2.
\item \emph{Middle identity ($E_0 \equiv E_1$):} apply Lemma~\ref{lem:middle} with both original sides restored.
\item \emph{Pass~3 ($E_1 \to$ after pass~3):} replace the hidden encodings of $\overline{Z}$ by uniform pairs via $\Gamma$ applications of Transition~2.
\item \emph{Pass~4 ($\to G_i$):} encode $Z$ on the hidden sides via $\Gamma$ applications of Transition~2.
\end{enumerate}

\begin{table}[!htbp]
\centering
\small
\begin{tabular}{lll}
\toprule
\textbf{Junction} & \textbf{Chosen side ($c$)} & \textbf{Undisclosed side ($1-c$)} \\
\midrule
$G_{i-1}$ & uniform pair & uniform pair \\
After pass~1 & encode $U$ & uniform pair \\
After pass~2 ($E_0$) & encode $U$ & encode $\overline{U}$ \\
Lemma~\ref{lem:middle} ($E_1$) & encode $Z$ & encode $\overline{Z}$ \\
After pass~3 & encode $Z$ & uniform pair \\
After pass~4 ($G_i$) & encode $Z$ & encode $Z$ \\
\bottomrule
\end{tabular}
\caption{Target-query slot distributions across the four passes from $G_{i-1}$ to $G_i$.}
\label{tab:four-pass}
\end{table}

Across all $Q$ queries, this incurs $4Q\Gamma$ signed LWE gaps for~\eqref{eq:lwe} and total statistical error at most $6Q\Gamma\delta$ per game bit ($2\delta$ per slot in Passes~2, 3, and~4). Every intermediate reduction retains the setup trapdoor $T_A$ and simulates the challenge directly with fresh encryption secret $s$. Only now, at $G_Q$, do we give up the trapdoor. Table~\ref{tab:switches} contrasts what each step reveals.

\section{Simulating the T\kern.32pt ranscript Without the Setup T\kern.32pt rapdoor}\label{sec:trapdoor-free}

With every key programmed, simultaneous rank lets us simulate $G_Q$ from a single challenge instance $([A \mid u], (v, v_*))$ of~\eqref{eq:lwe}. Presample the entire programmed state of Section~\ref{sec:encodings}, and write $t \in \{0,1\}^{t_0}$ for the bits of \emph{all} input strings (both values of every literal, using each slot's chosen side). Draw a uniform binary matrix $R \in \{0,1\}^{m \times t_0 g}$ partitioned into $g$-column blocks $R_\nu$, publish
\begin{equation}\label{eq:sim-D}
  D_\nu = A R_\nu + t_\nu G,
\end{equation}
so that $X_{\mathrm{all}} = AR$, and keep $R$ private. Answer every key query with ordinary programmed masks (Section~\ref{sec:encodings}) and the trapdoor-free trial simulator below. At the challenge, disclose the selected input strings and output
\[
  (v,\; v R_x,\; v_* + \Delta \mu_b),
\]
where $R_x$ restricts $R$ to the selected bit blocks.

\subsection{Simulating one trial}\label{sec:sim-trial}

Fix the complete state, public matrices, policy, programmed masks, and prior transcript. Because the simulator knows $t$, it forms the exact augmented trial matrix $M$ of Section~\ref{sec:encodings}. By Lemma~\ref{lem:erasure}, $M$ has full column rank $k$ modulo $3$, so Gaussian elimination modulo $3$ locates an invertible $k \times k$ row minor over $\Fthree$. Its determinant is coprime to $q = 3^{64h}$, hence a unit in $\Rring$, and eliminating with unit pivots selected modulo $3$ inverts that minor over $\Rring$ in polynomial time.

The real sampler retries one column at a time. The simulator retries the entire trial with the masks fixed, making at most $\lambda$ independent attempts and scoring $0$ on exhaustion.
\begin{enumerate}
\item Draw $Z = [Z_1 \mid \cdots \mid Z_k] \in O^{m \times kg}$ uniformly. Draw $W = [W_1 \mid \cdots \mid W_r]$ uniformly subject to
\begin{equation}\label{eq:sim-W}
  W (M \otimes I_g) = AZ - \beta^{\mathsf{T}} \otimes G
\end{equation}
by sampling the $r - k$ free $n \times g$ blocks uniformly and solving for the remaining $k$ blocks via the invertible minor. Every right-hand side has exactly $q^{n(r-k)g}$ solutions $W$.
\item Compute the openings $E_1, \ldots, E_k$ of~\eqref{eq:Ej} from this $W$ and the full $t$, and set $U_j = Z_j + R E_j$ over $\Zring$. Accept the trial if every entry of every $U_j$ lies in $I$.
\end{enumerate}

Equation~\eqref{eq:sim-W} gives $A Z_j = H_j$, so~\eqref{eq:Ej} and~\eqref{eq:sim-D} give $A U_j = A Z_j + X_{\mathrm{all}} E_j = P_j$. The norm bound in~\eqref{eq:Ej} and the binary entries of $R$ bound each entry of $R E_j$ in absolute value by $r b_0 g \le W_0$. This uniform bound matters because $E_j$ itself depends on $W$.

\begin{lemma}\label{lem:sim-trial}
For any regular matrix $A$, this simulated trial differs by at most $8kg\delta + \eta$ in $\TV$ from sampling independent uniform $W$ followed by uniform inner-box preimages $U_j \in I^{m \times g}$ satisfying $A U_j = P_j$.
\end{lemma}

\begin{proof}
A forward argument would have to track how the translation changes with the sampled blocks. Instead, we count backwards from an accepted pair. Fix any $W$ and any inner solution $U = [U_1 \mid \cdots \mid U_k] \in I^{m \times kg}$ satisfying $A U_j = P_j$. Because $E = [E_1 \mid \cdots \mid E_k]$ is uniquely determined by $W$ (and the fixed masks and $t$), there is a unique starting point $Z = U - RE$ producing $(W, U)$. By the uniform shift bound $\|RE\|_\infty \le W_0$, this $Z$ lies in $O^{m \times kg}$, and~\eqref{eq:Ej} forces~\eqref{eq:sim-W}. Conversely, every accepted attempt produces such a pair $(W, U)$. Hence every acceptable pair $(W, U)$ has identical single-attempt probability $S^{-mkg} q^{-n(r-k)g}$.

By regularity of $A$ applied across all $kg$ columns, the number of acceptable $U$ at any fixed $W$ lies in
\[
  |I|^{mkg} q^{-nkg} \big[(1 - \delta)^{kg},\; (1 + \delta)^{kg}\big].
\]
Consequently, each attempt succeeds with probability at least
\[
  (1 - 2W_0/S)^{mkg} (1 - \delta)^{kg} \ge (1 - 2/z^5)(1 - kg\delta) \ge \tfrac{1}{2},
\]
using $kg \le z^2$ and $g \ge \lambda$ so $kg\delta \le 1/8$. Conditional on acceptance and $W$, the output $U$ is \emph{exactly} uniform on the product of inner fibers. The marginal of $W$, however, favors larger fibers. Its density ratio relative to uniform lies between $(1 - x')/(1 + 2x')$ and $(1 + 2x')/(1 - x')$ where $x' = kg\delta$ (using $(1+\delta)^{kg} \le \sum_{j \ge 0} (kg\delta)^j \le 1 + 2x'$), contributing at most $8x' = 8kg\delta$ in $\TV$. The first accepted attempt has the same conditional law, and exhaustion occurs with probability at most $2^{-\lambda} = \eta$.
\end{proof}

For each simulated trial, conditional on any previous history on regular $A$, the probability of exhausting its attempts is at most $\eta$. A union bound over at most $QJ$ trials costs $QJ\eta$. This is the exhaustion term already present in the trial bound. We neither condition the transcript on joint survival nor divide by its probability. A boundary flag has a different effect: it changes the diagonal rows inside a trial and never causes the reduction to abort.

\subsection{Distribution of the noisy and uniform simulations}\label{sec:sim-dist}

For a noisy LWE input $(v, v_*) = (sA + e, su + e_*)$, we first replace the simulated trials so that the issuer needs only the public image of the private binary matrix. We work on regular $A$, charging at most $\delta$ once for the complement. For all $QJ$ trials in sequence we substitute the reference law of Lemma~\ref{lem:sim-trial} conditional on the entire history and private state. With reference fibers defined arbitrarily on irregular $A$, the replacements on the regular event have total $\TV$ cost at most $QJ(8k_0 g \delta + \eta)$.

Now keys depend on $R$ only through the published $D_\nu = AR_\nu + t_\nu G$, but the challenge still contains $sX + e R_x$. The client selects these columns after seeing the public matrices. A hash bound for a subset fixed in advance would not justify this step. Instead we apply~\eqref{eq:lhl-leak} across \emph{all} $t_0 g$ binary columns of $R$ before running the client, retaining $(A, s, e, u, e_*)$ and the independent full state: replacing $(AR, eR)$ by $(V_{\mathrm{unif}}, e K')$ for independent uniform $V_{\mathrm{unif}}$ and binary $K'$ costs at most $t_0 g \delta$ averaged over unrestricted uniform $A$, avoiding any adaptive-subset conditioning. With the shifts $t_\nu G$, the published $D_\nu$ become independent uniform, and the selected submatrix of $K'$ has the exact encryption law of~\eqref{eq:ct} (chosen after $x$ is fixed).

Finally we couple uniform $A$ to the trapdoor marginal at cost $\delta$ by~\eqref{eq:lhl}. We charge $\delta$ for irregularity. On regular $A$ we replace the reference inner fibers by the $\lambda$-capped real trapdoor sampler of Section~\ref{sec:real-sampler} at cost at most $Q J k_0 g \eta$. This recovers $G_Q$ with total statistical distance at most
\[
  e_{\mathrm{main}} = (3 + t_0 g)\delta + Q J \big(8 k_0 g \delta + (1 + k_0 g)\eta\big).
\]

On a uniform LWE input $(v, v_*)$, the scalar $v_*$ is independent of $[A \mid u]$, $v$, all pre-challenge messages, and all auxiliary coins, and enters solely through $v_* + \Delta \mu_b$. Hence the distributions for $b = 0$ and $b = 1$ are \emph{identical}, including all post-challenge adaptive queries and aborts, with no further approximation of $v R_x$.

\section{Single Reduction, Finite Coins, and Exact Object Sizes}\label{sec:final}

To turn the signed gaps into one test we need two counts: the number of capped draws in one run and the number of transitions across both challenge bits, rounded up for sampling. Write
\[
  \mathcal{C} = (Q + 1) z^{12}, \qquad M_0 = \up\big(2(4 Q \Gamma + 1)\big).
\]
Then $\mathcal{C}$ conservatively bounds the total number of non-power-of-two uniform draws executed in a single run of the real game or any reduction (excluding the supplied LWE input and client tape): setup and full state use at most $np + n + n t_0 g + 2\Gamma(nm + n + 1)$ draws; challenge generation uses at most $n + \Gamma_x$; each key query uses at most $2\Gamma(m + n + 3)$ slot draws plus $J \lambda n r_0 g$ matrix draws for $W$. All masks in~\eqref{eq:child-seeds} and~\eqref{eq:extra-bits}, plane data, binary columns, box starts, centered-binomial errors, and index padding use fair bits directly. The inequalities of Section~\ref{sec:params} place the total within $\mathcal{C}$, so replacing exact uniform draws by the $2\lambda$-capped sampler of Section~\ref{sec:params} costs at most $\mathcal{C}\eta^2$ per run.

The reduction joins the $4Q\Gamma$ mask transitions of Section~\ref{sec:adaptive} to the single main transition of Section~\ref{sec:trapdoor-free} for each bit $b \in \{0,1\}$. It traverses the path for $b = 0$ forward and that for $b = 1$ in reverse. Whenever the noisy input comes second, the test complements its output, including on abort. Specifically, for $b = 0$, Passes~1, 2, and~4 go from uniform to noisy (complemented), while Pass~3 and the main transition go from noisy to uniform; for $b = 1$, invert all output conventions.

The single distinguisher $\mathcal{D}$ samples an index uniformly in $[M_0]$ using fair bits, runs the corresponding test (outputting $0$ on padding), and returns its output. Writing $p_b$ and $u_b$ for the ideal real-game and uniform-input acceptance probabilities ($u_0 = u_1$), the exact telescoping sum is $(p_0 - u_0) - (p_1 - u_1) = p_0 - p_1$. In Sections~\ref{sec:adaptive} through~\ref{sec:trapdoor-free}, for each bit the mask changes cost $6Q\Gamma\delta$ and the trapdoor-free simulation costs $e_{\mathrm{main}}$, including bad matrices, sampler bias and exhaustion.

It remains to account for finite coins. We pay once for each real endpoint and twice for each implemented test, since the test runs under either input law. The total is at most $2(M_0+1)\mathcal{C}\eta^2$. Combining these bounds gives
\begin{equation}\label{eq:final-loss}
  \boxed{\displaystyle
  \Adv_{\mathrm{ABE}}
  \le M_0 \Adv_{\mathrm{LWE}}(\mathcal{D})
    + 2 e_{\mathrm{main}} + 12 Q \Gamma \delta
    + 2(M_0 + 1)\mathcal{C}\eta^2.}
\end{equation}
No nonuniform choice of signs is required; $Q = 0$ is valid, and for every polynomial client query bound $Q$, $M_0$ is polynomial, every additive term is negligible, and $\mathcal{D}$ executes the client at most once per call. This completes the proof of Theorem~\ref{thm:main}.

\paragraph{Exact bit-length layout.}
A residue in $\Rring$ takes $w$ bits and one in $\Zring/(2q)\Zring$ takes $w+1$ bits. Offset encoding a signed entry of $U_j$ takes $b_U = \lceil\log_2(4S+1)\rceil$ bits. Excluding the common tuple $(n, \ell, d)$ and the explicit policy description (for instance $4(N-1) + N\lceil\log_2(2\ell+2)\rceil$ bits for gate truth tables and leaves), Table~\ref{tab:sizes} lists exact bit lengths for the actual column and row counts $(k,r)$. Substituting $(k_0,r_0)$ in its last row gives an upper bound, not the length of every issued key. Every scheme object length and algorithm runtime has exponent \emph{zero} in $Q$.

\begin{table}[!htbp]
\centering
\small
\begin{tabular}{lr}
\toprule
\textbf{Object} & \textbf{Bit length} \\
\midrule
Public key ($\mathrm{mpk}$) & $w(nm + n + n t_0 g)$ \\
Master secret key ($\mathrm{msk}$, with $\mathrm{mpk}$ access) & $pg$ \\
Ciphertext (including attribute $x$) & $\ell + t_x + w(m + t_x g + 1)$ \\
Secret key (plus policy description) & $2\Gamma(mw + w + 1) + J(r n g w + k m g b_U)$ \\
\bottomrule
\end{tabular}
\caption{Exact bit lengths of the scheme objects ($Q^0$ dependence throughout).}
\label{tab:sizes}
\end{table}

\section{Optional Discrete-Gaussian Plain-LWE Variant}\label{sec:gaussian}

Given independent internal errors, the proof needs their support bound, not their precise law. This gives a separate instantiation from ordinary discrete-Gaussian decision-LWE at the same parameters $(q, n, m+1)$, where each error entry in~\eqref{eq:lwe} is drawn independently over $\Zring$ with probability proportional to $\exp(-j^2/n^2)$ (width $\sigma_{\mathrm{G}} = \Theta(n)$, giving the same polynomial ratio $q/\sigma_{\mathrm{G}} = \Theta(T^{64\log_2 3}/n)$). In all scheme algorithms and internal reduction steps, replace centered-binomial errors by the following finite dyadic approximation supported on $[-B, B]$ ($B = n^2$): set $N' = 2n^2 + 1$, $b' = \lambda + \lceil\log_2 N'\rceil + 4$, and $L' = 8n^2 + b'$. For each $|j| \le n^2$ with $a' = j^2/n^2$, clamp the truncated Taylor sum $\sum_{i=0}^{L'-1} (-a')^i / i!$ to $[0,1]$, normalize the resulting rational weights (using common denominator $n^{2L'} L'!$ of polynomial bit length, with unnormalized weight $1$ at $j = 0$), round each internal cumulative boundary down to a multiple of $2^{-b'}$, and sample using $b'$ fair bits.

Summing a geometric majorant and using normalizer at least $1$ bounds the two Gaussian tails $|j| > n^2$ by $2\exp(-n^2 - 2)/(1 - \exp(-2)) \le 2^{-n^2}$. By Taylor's theorem and $\ln(L'!) \ge \int_1^{L'} \ln x\,dx$, the pointwise truncation error before normalization is at most $(e n^2 / L')^{L'} \le 2^{-L'}$ (clamping cannot increase this). Comparing numerators and normalizers bounds the normalization $\TV$ error by $N' 2^{-L'}$, and rounding cumulative boundaries costs at most $N' 2^{-b'}$, so each error coordinate is within $2^{-n^2} + \eta$ of the exact discrete Gaussian. Since the proof of Theorem~\ref{thm:main} uses only independence and the support bound $[-n^2, n^2]$ of the internal errors, replacing the supplied LWE sample row by the discrete-Gaussian law merely replaces $\Adv_{\mathrm{LWE}}(\mathcal{D})$ in~\eqref{eq:final-loss} with
\[
  \Adv_{\mathrm{Gaussian\ LWE}}(\mathcal{D}) + (m + 1)(2^{-n^2} + \eta).
\]
No comparative hardness claim is made between centered-binomial and discrete-Gaussian error distributions.

\section{Structural Obstructions for Protected-Layer Grid Interfaces}\label{sec:obstruction}

Could an issuer allocate a cell to each query instead of drawing a fresh sharing matrix for each trial? In a \emph{protected-layer grid}, reuse can change the distribution of replies, while avoiding collisions costs space. The bounds concern this interface, not KP-ABE in general.

\subsection{Incompatible traces, repeated omissions, and saturated spans}\label{sec:grid-failures}

Consider a simulation that stores one private omission per symbol in a protected cell. Suppose two keys use the \emph{same row, protected layer and column}. Reuse can fail in two distinct ways:
\begin{itemize}
\item \emph{Incompatible traces.} Suppose independent key randomizations each support both rejecting words $(1,1)$ and $(s,s)$ on the same two-position schedule over $S_5$, where $s=(0\;1)$. Both products are the identity. If the cell permits positionwise mixing, their union also allows $(1,s)$, which sends $0$ to $1$. This requires both support and mixing.
\item \emph{Repeated private omissions.} Condition on a shared symbol with $H_{\mathrm{opt}}$ options. One uniform omission reused for both keys has mass $1/H_{\mathrm{opt}}$ on each diagonal pair. Independent uniform omissions have mass $1/H_{\mathrm{opt}}^2$ on every pair. The distance between these two conditional laws is $1-1/H_{\mathrm{opt}}$, not a bound for arbitrary transcripts.
\end{itemize}
For columns $v_j=(t_j,e_j)\in\Zring^D$ with distinct private unit coordinates, let $L=\operatorname{span}_{\mathbb Q}\{v_j\}\cap\Zring^D$. The unit coordinates recover the coefficients of every point of $L$, so they are integers. If a modular linear map $Y:\Rring^D\to\Rring^n$ kills every $v_j$, then $Y(L\bmod q)=\{0\}$ has index $q^n$ in $\Rring^n$. This says nothing about surjectivity on the full domain or the joint law of replies with repeated labels.

\subsection{Exact capacity and birthday lower bounds}\label{sec:grid-bounds}

The grid has $Q$ positions, $R$ rows, $C$ columns and $K$ layers, all positive integers:
\begin{enumerate}
\item Each position receives one row shared across all layers and one column in each layer.
\item Success means that a collision-free layer exists for each row, possibly a different layer in each row, chosen after seeing the assignment. In the stateless experiment the column draws must remain independent and uniform \emph{conditional on the entire row assignment}.
\item In the first cost model the ciphertext carries explicit arrays costing at least $aR+bC$ bits, or $K(aR+bC)$ for separate arrays per layer. Each key costs at least one bit. Here $a,b$ are fixed positive constants.
\end{enumerate}

\begin{proposition}[Deterministic capacity]\label{prop:capacity}
Success with arbitrary assignments is possible if and only if $Q \le RC$. Under the first size model,
\[
  |\mathrm{ct}| \cdot |\mathrm{sk}| \ge 2\sqrt{abQ}.
\]
\end{proposition}

\begin{proof}
Each of the $R$ rows accommodates at most $C$ positions without collision in its protected layer, giving $Q \le RC$; conversely, any injection into $[R] \times [C]$ repeated across layers succeeds. Expanding $(aR - bC)^2 \ge 0$ gives $(aR + bC)^2 \ge 4abRC \ge 4abQ$, which is sharp for a stateful counter, one layer, unit costs, and square $Q$. If setup carries the arrays instead, this bounds $|\mathrm{mpk}|\cdot|\mathrm{sk}|$, not ciphertext cost; if independent lanes of capacity $s$ per cell are explicitly paid with $|\mathrm{sk}| \ge s$, then $Q \le sRC$ yields a product bound of $2\sqrt{abQs}$. Proposition~\ref{prop:capacity} charges for explicit arrays of size $aR + bC$. It does not cover succinct commitments that implement distinct leaf operations without transmitting the arrays.
\end{proof}

\begin{proposition}[Independent stateless columns]\label{prop:stateless-grid}
Conditional on arbitrary row assignments with row occupancies $u_1, \ldots, u_R$ ($\sum_{i=1}^R u_i = Q$), suppose all column draws are independent and uniform over $[C]$. Define $p_C(u) = \prod_{j=0}^{u-1}(1 - j/C)$ for $0 \le u \le C$ and $p_C(u) = 0$ for $u > C$. Then the exact conditional success probability is
\begin{equation*}\label{eq:B1}
  \prod_{i=1}^R \big[1 - (1 - p_C(u_i))^K\big]. \tag{B1}
\end{equation*}
For independent uniform row draws, the exact unconditional success probability is the average of~\eqref{eq:B1} over $\sum_i u_i = Q$ with multinomial weights $Q! / (R^Q \prod_i u_i!)$.
\end{proposition}

\begin{proof}
In row $i$ and a fixed layer, avoiding all earlier columns succeeds with probability $p_C(u_i)$. Distinct rows and layers use disjoint coins, yielding~\eqref{eq:B1} (which already encompasses adaptive selection of the protected layer per row). Counting row-label sequences yields the multinomial weights.
\end{proof}

Setting $t = \lceil Q/R \rceil$, some row has occupancy at least $t$. Using $1 - y \le \exp(-y)$ for $y \ge 0$, equation~\eqref{eq:B1} is bounded above by $K \exp[-t(t-1)/(2C)]$ for every row assignment. Whenever success occurs with probability at least $1/2$ and $R \le Q/2$ (so $x = Q/R \ge 2$ and $t(t-1) \ge x^2/2$), minimizing $R + A/R^2$ at $R = (2A)^{1/3}$ gives
\begin{equation*}\label{eq:B2}
  C \ge \frac{t(t-1)}{2\ln(2K)} \ge \frac{Q^2}{4 R^2 \ln(2K)}, \qquad
  R + C \ge \frac{3}{2^{2/3}} \left(\frac{Q^2}{4\ln(2K)}\right)^{1/3}. \tag{B2}
\end{equation*}
For $R>Q/2$ the rows alone cost $\Omega(Q)$. Otherwise multiply~\eqref{eq:B2} by $K\min(a,b)$: since $K/(\ln(2K))^{1/3}\ge 2^{-1/3}$, separate arrays cost $\Omega(Q^{2/3})$. For any other fixed success threshold $\rho\in(0,1)$ replace $\ln(2K)$ by $\ln(K/\rho)$.

\paragraph{A costed upper bound.} For the separate arrays, consider integer confidence $L\ge1$, $R=\lceil Q^{2/3}\rceil$, $B_0=2\lceil Q^{1/3}\rceil+L$, $C=B_0^2$ and $K=L$. With independent uniform rows, $\mathbb E[2^{u_i}]=(1+1/R)^Q\le 2^{2\lceil Q^{1/3}\rceil}$. Markov's inequality and a union bound charge at most $R2^{-L}$ for exceeding $B_0$ in any row. Otherwise the per-row collision probability in one layer is at most $\binom{B_0}{2}/C\le1/2$. Independent layers and a union bound over rows cost another $R2^{-L}$. At the stated per-unit rates, the separate arrays therefore cost
\[
 K(aR+bC)=\Theta\!\left(L(Q^{2/3}+L^2)\right).
\]
Taking $L=\lceil\log_2(4R)\rceil$ gives success at least $1/2$ for $O(Q^{2/3}\log(2Q))$ array cost, not a constant-factor match. Taking $L=\lambda$ retains both the layer factor and the additive confidence term.

A different constraint arises when the interface requires simultaneous coset independence. In a free module $\Rring^D$, if $v_1, \ldots, v_s$ admit linear functionals $L_j$ with $L_j(v_i) = 0$ ($i \ne j$) and $L_i(v_i) \in \Rring^\times$, reducing modulo $3$ yields an invertible diagonal $s \times s$ product of rank at most $D$, forcing $s \le D$. Distinct tags alone imply neither linear independence (e.g., $(1,0),(0,1),(1,1)$ over $\Fthree$) nor unit self-pairing over non-field rings (e.g., $(3)$ modulo $9$ is self-orthogonal).

\subsection{Leaving the grid model: three deletion examples}\label{sec:exit-grid}

Table~\ref{tab:switches} contrasts the proof stages in Sections~\ref{sec:encodings} through~\ref{sec:trapdoor-free}. Each key trial has its own matrix rather than a reserved cell. The only shared choices that can become public are those on the challenge projection; Lemma~\ref{lem:middle} treats the two disclosure orders separately.

\begin{table}[!htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{3.5cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Proof stage} & \textbf{Choice visibility} & \textbf{Mechanism enabling $Q^0$ reuse} \\
\midrule
Per-query mask switch (with trapdoor $T_A$) & Both hidden sides presampled; $c$ selects one. & Undisclosed side uses $r_{1-c}$ only via $F_{1-c} r_{1-c}$, replaced once per comparison by a uniform LWE column; all other queries stay local. \\
Complementary encodings (Lemma~\ref{lem:middle}) & Either query or challenge may occur first. & Ordered bits depend only on $o = Z \oplus c$. In challenge-first order, unused choices outside $\Sigma_x$ remain independent fair bits before query $i$; in query-first order, unused choices may be correlated given $o$ (e.g., $C_1 \oplus T_1 = 1$ at AND on $00$), but remain permanently undisclosed while selected $Z|_{\Sigma_x}$ is uniform by rejection. \\
Trapdoor removal ($G_Q$) & Full input string $t$ fixed before key~1. & Every trial solves for fresh $W$ from its own full-rank matrix $M$; exact inner-box counting holds uniformly at every adaptive history. \\
Challenge row switch & All $D_\nu = A R_\nu + t_\nu G$ fixed before $x$. & Leftover hash~\eqref{eq:lhl-leak} retaining $eR$ applies jointly to all $t_0 g$ columns before attribute selection; payload uses independent column $u$. \\
\bottomrule
\end{tabularx}
\caption{How the four proof stages achieve $Q^0$ setup reuse across unrestricted adaptive queries.}
\label{tab:switches}
\end{table}

Three examples checked by \texttt{verify.py} isolate the effects of deletions in Sections~\ref{sec:common} through~\ref{sec:encodings}. They do not establish necessity for other constructions.
\begin{enumerate}
\item \emph{Selected-only rank is insufficient.} With columns $e_1, e_2, e_1 + e_2$ for a constant and opposite literals, every selected subset is linearly independent. Yet for $\beta = (1,0,0)$ the three share blocks obey $H_1 + H_2 - H_3 = G$ for every $W$, ruling out independent right-hand sides. Section~\ref{sec:planes} enforces rank across both values.
\item \emph{Omitting copy blocks frees an AND-gate copy.} For the first root equation at an AND gate with $z_0 = 0, z_1 = 1, R = 1$, we have $P = (1,0)$, $H = (0,1)$, and $d_y = y$. Deleting~\eqref{eq:extra-bits} through~\eqref{eq:z-def} and keeping only $B_j = \epsilon(P) A_j$ with~\eqref{eq:selector} removes that definition and both self-signs from the common system, leaving only the $\kappa = 1$ branch common on the third line and admitting the nonzero kernel vector $A_L = A_R = 0$, $B_L = B_R = 2$, $t_{0,L} = t_{0,R} = 1$, $t_{1,L} = t_{1,R} = -1$.
\item \emph{Raw rounding without erasure rows fails at the boundary.} For $z = 0$, $j = q - 1$, zero errors and $d' = 1$, equation~\eqref{eq:read} gives $y = q$. The raw bit is $1$ but flagged. Ignoring the flag can change a programmed column. This rules out raw rounding here, not every alternative to diagonal rows. For odd $q$, the bit $d'$ also gives the bijection $2v_* + d' \pmod{2q}$ in Transition~2.
\end{enumerate}

\begin{remark}[Public preimage validation and irregularity]\label{rem:irregularity}
Checking $A U_j = P_j$ does not certify agreement on every ciphertext. Fix a depth-$0$ true policy and the input strings. Honest issuance supports masks giving residual $D_0$ in every selected slot and masks giving $0$ in every selected slot. Both keys satisfy $A U_j = P_j$ even under fallback. The first succeeds on trial~1; the second erases every trial. This concerns fixed strings, not correctness averaged over fresh encryption coins. It neither verifies the hypotheses of the prefix-encryption or ABE barriers~\cite{LW14,BM23} nor invokes them in Theorem~\ref{thm:main}.
\end{remark}

\section{Scope, Concrete Overhead, and Finite Verification}\label{sec:verify}

Table~\ref{tab:params} reports ceilings of base-two logarithms of bit lengths, excluding the common tuple and policy as in Table~\ref{tab:sizes}. Its last size component is a \emph{secret-key cap}: both it and the gap $\lfloor\log_2(q/(8b_{\mathrm{dec}}))\rfloor$ use $(k_0,r_0)$ rather than the issued key's $(k,r)$. The reduction columns evaluate~\eqref{eq:final-loss} at $Q=n^{11}$.

\begin{table}[!htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrcrr}
\toprule
$(n, \ell, d)$ & $h$ & $w = \lceil\log_2 q\rceil$ & Gap & $\lceil\log_2\mathrm{bits}\rceil$ (mpk, msk, ct, sk cap) & $\lceil\log_2 M_0\rceil$ & Additive error $\le$ \\
\midrule
$(2, 1, 0)$ & $15$ & $1{,}522$ & $761$ & $(61,\; 27,\; 59,\; 57)$ & $37$ & $2^{-1877}$ \\
$(16, 16, 1)$ & $20$ & $2{,}029$ & $1{,}005$ & $(84,\; 33,\; 79,\; 75)$ & $83$ & $2^{-2484}$ \\
$(64, 64, 6)$ & $70$ & $7{,}101$ & $3{,}616$ & $(150,\; 41,\; 143,\; 136)$ & $159$ & $2^{-8855}$ \\
$(128, 128, 7)$ & $80$ & $8{,}116$ & $4{,}136$ & $(164,\; 43,\; 156,\; 149)$ & $181$ & $2^{-10176}$ \\
$(128, 128, 14)$ & $150$ & $15{,}216$ & $7{,}804$ & $(238,\; 45,\; 230,\; 222)$ & $252$ & $2^{-19065}$ \\
$(256, 256, 16)$ & $170$ & $17{,}245$ & $8{,}849$ & $(263,\; 48,\; 254,\; 245)$ & $284$ & $2^{-21720}$ \\
\bottomrule
\end{tabular}
\caption{Six finite parameter checks. The last size entry bounds the secret key. For each tuple, \texttt{verify.py} compares $h,q,w$, the size tuple and the noise bound at $Q\in\{0,1,n^3,n^{11}\}$.}
\label{tab:params}
\end{table}

For powers of two $n\ge64$, $\ell=n$ and $d=\log_2 n$, the argument of $\up$ in~\eqref{eq:params} is $528n^{10}+2^{14}+2n+2$, strictly between $512n^{10}$ and $1024n^{10}$. Thus $T=2^{10d+10}$ and doubling $n$ adds $10$ to $h$ and $640\log_2 3$ to $\log_2 q$. This identity is specific to that schedule. Evaluation at width $256q$ is impractical, and the rows carry no concrete security claim. We fix $\ell,d$ at setup and make no claim of depth succinctness. The theorem concerns public attributes and honest keys under chosen-plaintext security. It does not address malicious-key correctness or attribute hiding, and it gives neither chosen-ciphertext security nor general functional encryption.

\paragraph{Deterministic finite verification.}
The standard-library script \texttt{verify.py} uses exact integers and rationals. It checks the six rows, with scaling comparisons starting at $n=64,128,256$ on the logarithmic and doubled-depth schedules. Its matrix tests cover the $16$ gate tables, both root bits, depth-two mark and witness fixtures, affine planes, and erasure restoration. The $1{,}296$-column rank test on $2{,}024$ rows is at depth one. Other fixtures cover guard shifts, both uniformity identities, $16$ disclosure comparisons, hashing with leakage, box fibers, coupled preimages, unit minors, Gaussian rounding and signed telescoping. The two-slot evaluator runs on $50$ paths; in the ten toy rounding runs the same $E$ occurs with opposite signs, so $c_X E$ cancels. These runs do not test the general correlated-noise bound. For~\eqref{eq:B1} through~\eqref{eq:B2}, the $12{,}824$ assignments check capacity and the exact probability formula. Separate integer tests check steps in the lower bound, not the logarithmic implication itself. The general bounds require proofs. In particular, the guarantee for every adaptive history comes from counting preimages conditional on that history, not from the number of instances tested.

\paragraph{Lean~4 formalization.}
The companion archive \texttt{PolyLWEAdaptiveNC1KPABE.tar.gz} provides a Lean~4 formalization covering all seven numbered statements (Theorem~\ref{thm:main}, Lemmas~\ref{lem:matrix}--\ref{lem:sim-trial}, and Propositions~\ref{prop:capacity}--\ref{prop:stateless-grid}) in the finite adaptive model through two exported roots, \texttt{PolyLWEAdaptiveNC1KPABE.\allowbreak main\_theorem} (which incorporates the concrete nonvacuity witness \texttt{PolyLWEAdaptiveNC1KPABE.\allowbreak Examples.\allowbreak nonvacuity}) and \texttt{PolyLWEAdaptiveNC1KPABE.\allowbreak ingredients}. As documented in \texttt{SCOPE.md} inside the archive, the formalization models finite adaptive reductions and explicitly leaves uniform asymptotic complexity, decision-LWE hardness, and asymptotic IND-CPA outside its scope.

\section*{Author Contributions and Use of AI}

Peiwei Wu and Qian Peng conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean 4 formalization, verification scripting, and manuscript preparation.

\end{document}